\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{cite}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,needspace}
\usepackage{url}
\usepackage{embedfile}
\usepackage{float}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf1}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\Htwo}{H_2}
\newcommand{\trunc}[2]{\bigl[#1\bigr]_{\le #2}}
\title{\vspace{-16pt}On the spectral refutation of the\\Exponential Time Hypothesis}
\author{Stuart Hadfield\thanks{This note was generated (prior to 22 December 2026) with OpenAI ChatGPT through highly interactive, author-directed review of the cited proofs. AI-assisted checks are not independent peer review or formal verification.}\\[2pt]
\small USRA Research Institute for Advanced Computer Science\\[2pt]
\small\href{mailto:shadfield@usra.edu}{\texttt{shadfield@usra.edu}}}
\date{22 December 2026}
\hypersetup{pdftitle={On the spectral refutation of the Exponential Time Hypothesis},
pdfauthor={Stuart Hadfield},pdfsubject={Recovery, exact arithmetic and spectral parameters}}
\begin{document}
\embedfile[filespec=OpenAI-Apache-2.0.txt,mimetype=text/plain]{source/THIRD_PARTY_LICENSE_OpenAI.txt}
\embedfile[filespec=Research-Note-NOTICE.txt,mimetype=text/plain]{source/NOTICE.txt}
\nocite{openai,kintali,subbarao,ding1}
\maketitle\vspace{-14pt}

\begin{abstract}
This note explains and refines the spectral argument underlying OpenAI's refutation
of the Exponential Time Hypothesis (ETH), which asserts that 3-SAT cannot be
solved in subexponential time. Following Kintali, we explain how counting satisfying assignments of
sparse formulas suffices to decide general 3-SAT. The spectral method
divides the variables into small groups. If each clause involved only
variables from a single group, the total count would simply be the
product of the individual counts. To limit the dependencies introduced
by clauses that span several groups, we use a spanning forest to place
clauses alongside the variables they contain. Building on Subbarao's
aggregation method and Ding's interval construction, we encode the
remaining dependencies as weighted sums of bits and recover the exact
count by polynomial interpolation. For 3-CNF formulas with $N$ variables and $O(N)$ clauses,
our algorithm uses polynomial space and runs in time
$2^{O(N(\log\log N)^{3/2}/\sqrt{\log N})}$. This reduces the exponent
in OpenAI's interpolation bound by a factor of order $\sqrt{\log\log N}$,
although OpenAI's separate tensor-contraction algorithm achieves a smaller
asymptotic exponent. 
%
For the specified padded intervals and cuts, we prove that the resulting cost estimate is asymptotically tight in a model of shared rational linear queries for arbitrary polynomials of the prescribed degrees. 
We leave open whether the structure of SAT clauses lets us recover
the count from fewer evaluations.
\end{abstract}

\section*{Overview}
The Exponential Time Hypothesis (ETH) asserts that there is a positive lower
bound on the exponential rate of algorithms for 3-SAT~\cite[p.~368]{ip}.
It underlies many conditional lower bounds in computational complexity,
including bounds that rule out subexponential-time algorithms for other
problems. Its refutation leaves open whether 3-SAT can be solved in polynomial time.

In 3-SAT we ask whether some assignment satisfies every clause of a
Boolean formula with at most three literals per clause. The argument of
OpenAI and Kintali~\cite{openai,kintali} gives a deterministic algorithm
taking $2^{\varepsilon n}$ times a polynomial in the input size for any
fixed $\varepsilon>0$, where $n$ counts variables. The constants can be very large (Section~\ref{sec:decision}).

The key is to count solutions of sparse formulas. Can we count within
small groups of variables without losing track of clauses that connect them?

\paragraph{Status (22 December 2026).}
This is an unrefereed exposition with proof variants. OpenAI describes
its released manuscripts as ``raw research data''~\cite{openai-release}.
The \href{https://mathcommunity.github.io/oai-math-revised/papers/The-Exponential-Time-Hypothesis-is-False-October-25-2026/}{community record}
reports an independent build of the Lean formalization. We follow the
written argument. We have not audited the formal proofs or checked
that their statements match the paper.

\paragraph{Author remark (22 December 2026).} While further improvements and independent verification were planned for this note before posting, as of today ChatGPT now tells me it \lq\lq can’t undertake the requested mathematical development or adversarial validation of the faster general SAT algorithm, given its implications for cryptanalysis\rq\rq\ which would seem to preclude or delay further development. 

Ironically, the proof these models can no longer assist in refining is OpenAI’s own!


\section{Purpose and proof plan}\label{sec:purpose}
We follow OpenAI's spectral counting argument~\cite{openai} and Kintali's
derivation of the decision result~\cite{kintali}. Sparsification expresses the input formula as a disjunction of formulas
with linearly many clauses each. To decide satisfiability, it suffices to
determine whether any of these formulas has a positive count, even if
they share satisfying assignments.

\begin{theorem}[OpenAI, fixed-rate formulation of Kintali]
\label{thm:decision}
For every fixed $\varepsilon>0$, there are positive constants
$C_\varepsilon,c_\varepsilon$ and a deterministic algorithm deciding
3-SAT on $n$ declared variables and $m$ explicitly listed clauses in at most
\[
 C_\varepsilon(n+m+1)^{c_\varepsilon}2^{\varepsilon n}
\]
bit operations.
\end{theorem}
The algorithm and its constants may depend on $\varepsilon$, fixed
before the input is given. This suffices to contradict ETH in its
positive-rate formulation~\cite[p.~368, Theorem 1]{ip}.

\paragraph{What this note adds.}
We reduce the information that groups of variables need to exchange.
A spanning forest keeps many variable occurrences in the same group as their
clause. Building on Subbarao's aggregation~\cite{subbarao} and Ding's interval
construction~\cite{ding1}, we use the total degree of each clause product to limit how many
combinations of measurements we sample. For $N$ variables and $O(N)$ clauses we obtain a polynomial-space algorithm running in time $2^{O(N(\log\log N)^{3/2}/\sqrt{\log N})}$. This saves a factor of order $\sqrt{\log\log N}$
in the exponent of OpenAI's interpolation bound
(Corollary~\ref{cor:bands}). 
The improvement in the interpolation exponent comes from combining interval-based reconstruction with a joint-degree bound on the measurements that must be sampled. An adaptation of Ding’s layer-deletion construction also gives this asymptotic order. Our boundary construction retains every Walsh layer, gives a smaller elementary measurement allowance, and permits a matching analysis of the attainable dimension for the specified padded intervals and cuts. 
OpenAI's separate tensor-contraction algorithm
achieves a smaller asymptotic exponent. Theorem~\ref{thm:attain} gives a
matching lower bound on interpolation cost for our padded intervals and cuts in a restricted model of shared
linear queries over the rationals. SAT clause products may still admit faster recovery.

\paragraph{The central difficulty.}
If every clause lay within one group, we could multiply the group counts.
A single clause spanning two groups can invalidate that calculation.
The spectral construction replaces the count by a polynomial whose value
at zero is the desired count. At selected interpolation nodes the sum
over assignments separates into group sums once a few measurements are
fixed. Can we preserve this separation when computing the required Taylor coefficients?

\paragraph{How many evaluations are needed?}
Let $q$ be the largest Taylor order required at one node.
Subbarao~\cite[Corollary~11.2]{subbarao} merges two nested subset choices,
reducing the number of calls from the sum on the left to the one on the right.

\begin{equation}\label{eq:saving}
 \sum_{u=0}^{\min(q,N)}2^u\binom Nu
 \quad\longrightarrow\quad
 M_q=\sum_{u=0}^{\min(q,N)}\binom Nu.
\end{equation}
For arbitrary polynomial families, even adaptive shared linear queries
require $M_q$ calls in the worst case (Proposition~\ref{prop:queries}).
The SAT algorithm evaluates group sums without listing all $2^N$ assignments
at any one point.

\paragraph{What must the groups share?}
A group knows its own variables. It needs only the contribution of other
groups to each linear form. Even when these contributions are large or
negative, we can interpolate at small nonnegative integers. The total
degree limits which combinations we need (Proposition~\ref{prop:integer-thinning}).

\paragraph{Other proofs and expositions.}
Anthropic~\cite{anthropic} uses recursive tensor contraction.
Mazor and Pass~\cite[Theorem~1 and Remark~9]{mazor-pass} use geographic
information retrieval and obtain the same exponent order as Appendix~\ref{app:rate}
for counting with at most three occurrences per variable. A bound on the
average alone permits high-degree variables. O'Donnell~\cite{odonnell}
emphasizes parity approximation and a matrix formulation of OpenAI's proof.
Dias and Lima~\cite{dias-lima} analyze its constants and crossover sizes.
Their Theorem~8.1 gives a treewidth barrier for all DP-type schemes in their
clause-product cost model. Appendix~\ref{app:forest} distinguishes full-array
costs from costs on the formula itself. Deterministic simulations of
nondeterministic computation~\cite{strassle-subercaseaux} and parameterized
algorithms under explicit SAT and counting premises~\cite{kundu-et-al}
use results beyond Theorem~\ref{thm:decision}.

\nocite{ipz}
\paragraph{Scope of the comparison.}
Let $s$ denote the spectral parameter of Section~\ref{sec:decision} and $B$ a fixed clause density bound, so $m\le BN$. At Kintali's array budget $s^{2s^4}$, the subset identity alone
changes a lower-order term. Choosing different spectral parameters
reduces the exponential rate bound for formulas with at most three occurrences per variable from
$O(\log s/s)$ to $O((\log s)^{3/2}/s^2)$
(Appendices~\ref{app:design} and~\ref{app:rate}).
Theorem~\ref{thm:improved} reduces the leading coefficient by
using fewer measurements and deforming fewer occurrences.
Corollary~\ref{cor:bands} further reduces the order to
$O_B((\ln s)/s^2)$ by changing the polynomial on successive
intervals of Walsh weights.

For fixed clause density, the uniform schedule in
Appendix~\ref{app:rate} gives the same order of exponent as OpenAI's
rational interpolation argument,
$O_B(N(\log\log N)^2/\sqrt{\log N})$. The interval construction saves a factor
of order $\sqrt{\log\log N}$ in this estimate. Their separate
tensor-contraction argument gives $O_B(N/\sqrt{\log N})$
\cite[Theorem~1.1 and Appendix~D]{openai}.

Kominers~\cite[Lemma~6 and Sections~4.2--5]{kominers} gives a cyclic
placement for bounded occurrences and explicitly splits each exceptional
vector across at most two groups.

\paragraph{Recovery and related lower bounds.}
The weights, factorization and call count in~\eqref{eq:saving} are due to
Subbarao~\cite[Theorem~11.1 and Corollary~11.2]{subbarao}.
A shared query applies the same linear functional to each polynomial $p_x$.
Proposition~\ref{prop:queries} allows arbitrary families, while
Proposition~\ref{prop:integer-thinning} exploits the joint degree of SAT clause products.

Ding bounds the degree for a shared measurement matrix on the Boolean
cube~\cite[Theorems~A--C]{ding1} and gives exact binary ranks for paired recovery
at degrees $0$ and $Q-2$~\cite[Theorem~1]{ding3}. At both endpoints a direct
sum over swap orbits strictly increases the common rank for $Q\ge2$.
Our measurements read one source group and may vary by node.
Theorem~\ref{thm:faces} bounds ranks within swap orbits for a restricted
matrix family. Its lower bound requires a fixed residual matrix $I-K$.
Measuring the boundary between adjacent Walsh layers on each face preserves
the orbits but leaves this model. Adapting the deletion of whole layers in Ding's Theorem~A
gives the same order with a larger elementary measurement allowance
(Section~\ref{sec:bands}). Ding also allows node-dependent groups and proves
a mismatch rank inequality and a visit bound~\cite[Theorems~3--4]{ding2}.
For his graph family, balanced groups, polynomial array size and three visit
assumptions, his Theorem~6 gives log-cost $\Omega(N\log\log N/\sqrt{\log N})$.

The closest cost comparison is Ding's bound~\cite[Eq.~(F.A4)]{ding5}.
Under his placement assumptions the logarithm of the visit count
is $\Omega(N(\log\log N)^2/\sqrt{\log N})$ for routines enumerating
Taylor pairs, attainable summaries and assignments of a largest group. Our integer
interpolation samples a simplex that may include unattainable values
and omit attainable ones. For example, a measurement $5x$ on one bit
takes values $0,5$, whereas a linear polynomial in that measurement
can be recovered from its values at $0,1$. 

Rank still constrains the cost of sampling.
For $M-u\ge k$, the simplex in \eqref{eq:degree-cost} contains
$\{0,1\}^k$, so its size is at least $2^k$. This bound holds even without visiting every reachable tuple. Proposition~\ref{prop:fullarray}
uses the determinant argument directly.
Proposition~\ref{prop:actual} applies it to selected occurrences
with a sum of row degrees and a charge for the joint simplex.

Ding's other analyses concern representations of the final output
\cite{ding4}, information retained at finite precision~\cite{ding6,ding7}
and the tensor-contraction time bounds~\cite{ding8}. The estimates
below concern the intermediate interpolation step.

\paragraph{Guide to the proof.}
Sections~2--4 derive the recovery identity, separate the groups and justify
division in a residue ring. With Appendix~A these prove Proposition~\ref{prop:sparse}.
Section~5 uses decision sparsification~\cite[Corollary~1]{ipz} to deduce
Theorem~\ref{thm:decision}. Section~6 discusses limitations.
The decision proof uses neither the refutation as a premise nor the sharper estimates in Appendices~B--D on the exponent, ranks and clause placement. We make no claim about verification of other proofs. Appendix~\ref{app:checks} compares the
source proofs and describes the finite checks.

\paragraph{Conventions.}
Write $[N]=\{1,\ldots,N\}$. A Boolean vector is also identified with its
support. We write $x\supseteq U$ when $x_i=1$ for every $i\in U$, and
$\one_U$ for the indicator of $U$. The weight $|x|$ is the number of its nonzero
coordinates. Empty products are one. Logarithms have base two unless
written $\ln$. The notation $\poly_s$ allows constants and polynomial
degree to depend on the fixed parameter $s$. Input encodings use binary
variable indices and explicit clause delimiters. All bit bounds include
reading and preprocessing them.

\section{Recovering a diagonal sum from one subset}\label{sec:recovery}
The starting identity is OpenAI's Boolean-differences recovery
\cite[Lemma 3.3 and Eq.~(3.14)]{openai}, also used in
Kintali's Proposition~2.1~\cite{kintali}. We regroup its two subset
indices as in Subbarao~\cite[Section~11]{subbarao}. In his
Eq.~(38) substitute $w=-y$ and multiply by $y^{|U|}$. Truncation
at $q-|U|$ then becomes truncation at $q$ in the shifted expression,
and the final evaluation at $w=-1$ becomes evaluation at $y=1$.

Let $\A$ be any commutative ring with identity. For a polynomial in $y$,
$\trunc{f(y)}q$ denotes its terms of degrees zero through $q$. Equivalently,
it is the distinguished degree-at-most-$q$ representative modulo
$y^{q+1}$. This convention matters when the representative is evaluated
at $y=1$.

\begin{lemma}[One-subset recovery, Subbarao]\label{lem:thin}
For each $x\in\{0,1\}^N$, let
$p_x(X_1,\ldots,X_N)\in\A[X_1,\ldots,X_N]$ have total degree at most
$q\ge0$. The dependence of $p_x$ on $x$ is unrestricted. Define
\begin{equation}\label{eq:S}
 S(y)=\trunc{
 \sum_{\substack{U\subseteq[N]\\|U|\le q}}y^{|U|}
 \sum_{x\supseteq U}(1-y)^{|x|-|U|}p_x(\one_U)
 }q.
\end{equation}
Then
\begin{equation}\label{eq:readout}
 S(1)=\sum_{x\in\{0,1\}^N}p_x(x).
\end{equation}
\end{lemma}
\begin{proof}
For fixed $x$, reduce to multilinear monomials on the cube.
In the full sum over $U\subseteq\supp x$, a monomial $X_E$ contributes
$x_Ey^{|E|}$ by the binomial theorem on $\supp x\setminus E$ when
$E\subseteq\supp x$, and zero otherwise. The result has degree at
most $q$. Omitting $|U|>q$ changes no retained coefficient.
Evaluation at one now gives the claim over any such ring.
\end{proof}

\subsection{The weights that merge the two loops}
Define the integer weights
\begin{equation}\label{eq:weights}
 w_k(b)=\sum_{j=0}^{\min(k,b)}(-1)^j\binom bj,
 \qquad k,b\ge0.
\end{equation}
Evaluating the truncated expression in \eqref{eq:S} gives the equivalent
identity
\begin{equation}\label{eq:weighted}
 \sum_xp_x(x)=
 \sum_{\substack{U\subseteq[N]\\|U|\le q}}
 \sum_{x\supseteq U}
 w_{q-|U|}(|x|-|U|)p_x(\one_U).
\end{equation}
In the usual Boolean coefficient expansion, an outer support $E$ is
enumerated and its coefficient is recovered by summing over $U\subseteq E$.
For fixed $x\supseteq U$, collecting all occurrences of this $U$ gives
\[
 \sum_{\substack{U\subseteq E\subseteq\supp x\\|E|\le q}}
 (-1)^{|E|-|U|}=w_{q-|U|}(|x|-|U|).
\]
This is the regrouping behind \eqref{eq:saving}. It is also a Boolean
case of interpolation on lower sets~\cite{dyn-floater}. On the active
coordinates of $x$, use the lower set of binary indices of weight at
most $q$. The block below $U$ allows arbitrary bits on $U$ and fixes
the remaining bits to zero. At the all-ones point its tensor interpolant
returns $p_x(\one_U)$. The alternating block coefficient of Dyn and
Floater sums over precisely the supersets $E$ above.

The weights themselves need only polynomial work. For $b\ge1$,
$w_k(b)=0$ when $k\ge b$, and otherwise
$w_k(b)=(-1)^k\binom{b-1}k$. Also $w_k(0)=1$.
The closed form follows from Pascal's identity by cancellation of
adjacent partial binomial sums.
The generating variable $y$ will let us use these weights without
coupling the variable groups through their total Hamming weight.

\subsection{How many common evaluations are needed?}
One query at $b\in\A^N$ returns the entire vector $(p_x(b))_x$.
More generally a shared linear query chooses one $\A$-linear
functional $\lambda$ on the polynomials of degree at most $q$ and
returns $(\lambda(p_x))_x$. It may depend on earlier answers.
Only the number of queries is charged.

\begin{proposition}[Shared linear queries]\label{prop:queries}
Over any nonzero commutative ring with identity, the deterministic
worst-case query complexity of computing $\sum_x p_x(x)$ for the
families of Lemma~\ref{lem:thin} is exactly $M_q$ in either model. Over a finite
ring, the same worst-case cap is necessary for randomized algorithms
with success probability greater than $1/2$ on every input.
Both conclusions hold over $\A=\mathcal R[z]/(z^{q+1})$ even with
the promise $\deg_X[z^j]p_x\le j$ for $0\le j\le q$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:thin} supplies the $M_q$ points $\one_U$.
For the converse, take any list of fewer linear queries. Form the matrix
of their values on the $M_q$ multilinear monomials $X_E$,
$|E|\le q$. Its kernel contains a nonzero vector even over a ring
with zero divisors. Indeed, take a largest square submatrix with
nonzero determinant, allowing the empty determinant $1$. There is
a spare column. Adjoin it and take the vector of signed maximal
minors of the resulting rectangle, extended by zero on all other
columns. One coordinate is the original nonzero determinant up
to sign. The dot product with any row vanishes by cofactor expansion,
using a repeated row or maximality.

The resulting nonzero polynomial $f$ satisfies $\lambda(f)=0$ for every query on this list.
Some $f(x_*)$ on the Boolean cube is nonzero, since the matrix
$(\one_{E\subseteq U})_{U,E}$ for $|U|,|E|\le q$ is unit lower triangular
in size order. On the all-zero transcript set $p_{x_*}=f$ and all
other polynomials to zero. This preserves every answer and hence the
adaptive sequence of queries, but changes the desired sum.
For the promised families over the truncated ring, use constant terms
of the query matrix to construct $f$ over $\mathcal R$ and put
$p_{x_*}=z^q f$. Indeed $\lambda(z^q f)=z^q\lambda(f)$, so only
the constant coefficient of $\lambda(f)$ matters. The target changes
by the nonzero element $z^q f(x_*)$.

For a finite ring, draw the family uniformly from the additive group
of multilinear families of degree at most $q$, imposing the coefficient
promise when applicable. Fix the algorithm's coins. Conditional on any
transcript shorter than $M_q$, the possible families are uniform on
a coset of the kernel of the corresponding linear map. Indeed,
the answers determine the successive queries. The target is additive
and its image on this kernel has at least two elements by the preceding
construction. It is therefore uniform on a coset of size at least two.
Hence an algorithm always using fewer than $M_q$ queries succeeds
with probability at most $1/2$ under this input distribution, even
after averaging over coins.
\end{proof}

Over $\mathbb F_p$ or $(\Z/p^e\Z)[z]/(z^{q+1})$ every nontrivial
additive subgroup has size at least $p$ for prime $p$. The same argument
bounds success on the uniform input by $1/p$ whenever fewer than $M_q$
queries are always used. For success $1-\delta$ on every input the
worst-case expected number is at least
$(1-\delta/(1-1/p))M_q$, by separating transcripts of length at least
$M_q$. These bounds allow arbitrary computation between queries.
They do not apply to algorithms that inspect the formula or use
additional relations among the $p_x$.

\section{Preserving the separation into groups}\label{sec:group}
\subsection{The deformation and its local data}
Let $F$ have $N$ declared variables and width at most three. Delete
tautologies, repeated literals within a clause and duplicate clauses.
An empty clause gives count zero. If $N=0$, evaluate the remaining
constant formula directly. Otherwise retain all variables, including
unused ones. Write $I_e$ for the variables in clause $e$. Fix a positive
integer $B$ bounding the incidence density as follows.
\begin{equation}\label{eq:incidences}
 |I_e|\le3,\qquad M:=\sum_e|I_e|\le3BN .
\end{equation}
We can take $B=1$ when every variable occurs at most three times.
The converse need not hold, since the incidence bound permits individual variables of high degree.
For a clause put
\[
 \Phi_e((X_v)_{v\in I_e})=1-\prod_{v\in I_e}(1-\ell_{e,v}(X_v)),
\]
where $\ell_{e,v}(X_v)$ is $X_v$ or $1-X_v$ according to its literal's
sign. Thus
$\#F=\sum_x\prod_e\Phi_e((x_v)_{v\in I_e})$.

Fix positive integers $r,Q,R$, with $r\ge2$, and a positive rational
$\tau$. Write $L=r^Q$ and $D=L^2$. Suppose rational polynomial forms $L_{e,v}(T;X)$ are supplied,
homogeneous and linear in $X$, such that
\begin{equation}\label{eq:forms}
 L_{e,v}(0;X)=X_v,\qquad \deg_T L_{e,v}\le R.
\end{equation}
At every integer node $t\in[Q]$ the supplied data satisfy the following conditions.
\begin{enumerate}
\item The variables are partitioned into $r$ groups $S_{t,g}$, possibly
empty, each of size at most $\lceil N/r\rceil$.
\item Each factor $e$ has one assigned group $\sigma_t(e)$.
\item There are at most $2B\tau N$ integer linear measurements, each
supported in one group with coefficient $\ell_1$ norm at most $2^{Q-1}$.
In addition, at most $9L$ individual variables may be measured
separately, each in the group containing that variable.
\item Each $L_{e,v}(t;X)$ is an explicitly supplied rational linear
combination of variables in $S_{t,\sigma_t(e)}$ and of the measurements.
The same assigned group works for all inputs of factor $e$.
\end{enumerate}
Appendix~\ref{app:design} derives these data from the original spectral
construction for the parameters used below. The present section first
explains the recovery algorithm from this interface.

Define the counting polynomial and recovery order by
\begin{equation}\label{eq:H}
 H(T)=\sum_{x\in\{0,1\}^N}\prod_e\Phi_e((L_{e,v}(T;x))_{v\in I_e}),
 \qquad q=\lfloor MR/Q\rfloor,\quad J=q+1.
\end{equation}
We have $H(0)=\#F$, $\deg H\le MR$, and $QJ>MR$.
In Appendix~\ref{app:design} the forms for heavy variables are constant
in $T$. If $M_L$ incidences involve light variables, we can replace
$MR$ by $M_L(R-1)$ in the order choice. We keep the looser bound
for comparison.
Consequently the first $J$ coefficients of $H(t+z)$ at every $t\in[Q]$
determine $H$. These truncated Taylor expansions will also be called
jets. Computing them is the main use of Lemma~\ref{lem:thin}.

\subsection{Low Taylor order gives low Boolean degree}
Fix a node $t$ and work first in $\A=\Q[z]/(z^J)$. Put
\begin{align}
 \Delta L_{e,v}(z;X)&=L_{e,v}(t+z;X)-L_{e,v}(t;X),\label{eq:delta}\\
 p_x(X)&=\prod_e\Phi_e\bigl((L_{e,v}(t;x)+\Delta L_{e,v}(z;X))_{v\in I_e}\bigr)
 \pmod{z^J}.\label{eq:px}
\end{align}
Every $X$-dependent correction is divisible by $z$. A coefficient of
$z^j$ can therefore involve at most $j$ such linear corrections and has
$X$-degree at most $j$. After reduction modulo $z^J$, $p_x$ has total
$X$-degree at most $q$. The dependence on the summation assignment $x$
remains in its base values $L_{e,v}(t;x)$, which is why the arbitrary
family dependence in Lemma~\ref{lem:thin} is useful. Substituting $X=x$
in \eqref{eq:px} gives
\[
 \sum_xp_x(x)=H(t+z)\pmod{z^J}.
\]

Fix a retained subset $U$. Its corrections
$\Delta L_{e,v}(z;\one_U)$ are independent of $x$. Write $x_g$ for the
restriction of $x$ to $S_{t,g}$ and $C_{t,g}x_g$ for that group's
measurement vector. Enumerate all integer tuples $\mu=(\mu_g)_g$ in
the measurements' ranges. A signed integer row on Boolean variables
takes values between the sum of its negative entries and the sum of
its positive entries. This gives at most $2^{Q-1}+1\le2^Q$ integers
per row and two per separately measured bit, for at most
$2^{2B\tau NQ+9L}$ tuples.
For fixed $\mu$, the node representation replaces every base form by
a function of $x_{\sigma_t(e)}$ and $\mu$. Let
$A_{t,g,U}(x_g;\mu,z)$ be the product of the corrected factors assigned
to group $g$.

With $U_g=U\cap S_{t,g}$, finite distributivity gives
\begin{equation}\label{eq:group}
 \sum_{x\supseteq U}(1-y)^{|x|-|U|}p_x(\one_U)
 =\sum_\mu\prod_{g=1}^r
 \left[
  \sum_{\substack{x_g\in\{0,1\}^{S_{t,g}}\\
    C_{t,g}x_g=\mu_g,\ x_g|_{U_g}=1}}
  (1-y)^{|x_g|-|U_g|}A_{t,g,U}(x_g;\mu,z)
 \right].
\end{equation}
Each full assignment has exactly one measurement tuple. Once the tuple
is fixed, all constraints and all factors separate by group. The exponent
$|x|-|U|$ also splits into a sum of group weights. These facts prove
\eqref{eq:group}, including when measurements are redundant. An
infeasible tuple contributes zero. An empty group has one empty
assignment.

Compute the right side in $\Q[z,y]/(z^J,y^{q+1})$, multiply by
$y^{|U|}$, and sum over $|U|\le q$. Select its degree-at-most-$q$
representative in $y$ and set $y=1$. Lemma~\ref{lem:thin} returns all
$J$ Taylor coefficients at $t$. Thus carrying a polynomial in $y$
removes the second subset loop while retaining group separation.

For the same reason one may apply the thinning identity only to the
variables that occur in the corrections $\Delta L_{e,v}$. For each
fixed assignment of the other bits, thin the remaining coordinates
and then sum over the fixed bits within their groups. In
\eqref{eq:group} the exponents then count only the active coordinates.
In particular, if $N_L$ distinct light variables occur, the construction
needs at most $\sum_{u\le\min(q,N_L)}\binom{N_L}{u}$ subsets. Heavy
bits still enter through the measurements.

\begin{proposition}[Recovery cost]\label{prop:cost}
For the supplied fixed-parameter data above, the Taylor data and $H(0)$
can be recovered with
\begin{equation}\label{eq:cost}
 \poly(N+1)
 \left(\sum_{u=0}^{\min(q,N)}\binom Nu\right)
 2^{2B\tau N Q+9L+N/r}
\end{equation}
coefficient-ring operations. One may use $\Q$, or a residue ring in
which every supplied rational denominator and every nonzero node
difference is invertible. The polynomial may depend on the fixed
parameters.
\end{proposition}
\begin{proof}
For each $U,\mu$, scan each group's assignments separately. Their total
number is at most $r2^{\lceil N/r\rceil}\le 2r2^{N/r}$. All factors,
measurement constraints and coefficient arrays have polynomial size.
The bivariate arrays have at most $J(q+1)=O(N^2)$ entries for fixed
parameters. Even naive multiplication takes polynomial work. There are
$Q$ nodes. Hermite recovery, as detailed next, is polynomial work in
their total jet length. This proves \eqref{eq:cost}.
\end{proof}
This proposition counts ring operations. It alone does not bound the bit
length of arbitrary supplied rational coefficients. The explicit fixed
construction in the appendix supplies the additional arithmetic control.

\subsection{Thinning the integer measurements}\label{sec:integer-thinning}

In \eqref{eq:group} the cost of a measurement depends on its range.
There is another way to separate the groups. We can evaluate at
small nonnegative integers, even if the actual measurements are
negative or very large. The number of evaluations then depends on
the total degree.

For $a\in\Z$ and $j\ge0$ use the integer binomial coefficients
$[w^j](1+w)^a$, including
$\binom{-a}j=(-1)^j\binom{a+j-1}j$ for $a>0$.
Consider the formal series
\[
 \mathcal T_a f(w)=\sum_{b\ge0}\binom ab w^b(1-w)^{a-b} f(b).
\]
Only finitely many terms contribute to each coefficient. For
$f_j(b)=\binom bj$ we have
\begin{equation}\label{eq:binom-thin}
 \mathcal T_a f_j(w)=
 \binom aj w^j
 \sum_{d\ge0}\binom{a-j}d w^d(1-w)^{a-j-d}
 =\binom aj w^j .
\end{equation}
The first equality uses
$\binom ab\binom bj=\binom aj\binom{a-j}{b-j}$ for $b\ge j$.
The sum is one by the binomial series at $w/(1-w)$.
Every monomial $b^m$ is an integer linear combination of the $f_j$
for $j\le m$, by $b f_j=j f_j+(j+1)f_{j+1}$.
Consequently $\mathcal T_a$ sends any polynomial of degree at most $m$
over a commutative ring with identity to a polynomial of degree at most
$m$ whose value at one is $f(a)$. All integer weights are formed
before passage to the ring. In several coordinates take products of the
weights, with the same $w$. The same conclusion holds for total degree.

\begin{proposition}[Recovery by total degree]\label{prop:integer-thinning}
Suppose there are at most $k$ group-supported integer measurements
at each node in addition to the separately measured bits.
Under the hypotheses of Proposition~\ref{prop:cost}, a second
bound on the number of ring operations is
\begin{equation}\label{eq:degree-cost}
 \poly(N+1)\,2^{9L+N/r}
 \sum_{u=0}^{\min(q,N,M)}\binom Nu\binom{M-u+k}{k}.
\end{equation}
In particular, $\binom{M+k}{k}$ can replace the factor
$2^{2B\tau NQ}$ in \eqref{eq:cost}.
\end{proposition}

\begin{proof}
Fix a node and enumerate the separately measured bits, enforcing
them in their own groups. Write $\mu_i(x)$ for the remaining
measurements, padding by zeros to length $k$. In \eqref{eq:px}
replace their values in the base forms by indeterminates $Y_i$.
Call the resulting polynomial $P_x(X,Y)$. Then
$P_x(X,\mu(x))=p_x(X)$. Modulo $z^J$ its $X$-degree is at most $q$.
Its joint degree in $X,Y$ is at most $M$, since each incidence
contributes at most one affine factor.

Thin the Boolean coordinates of $x$ at $yw$ as in
Lemma~\ref{lem:thin}, and the integer coordinates of $\mu(x)$ at $w$
as in \eqref{eq:binom-thin}. For each $x$ this gives the sum of
\begin{equation}\label{eq:joint-thinning}
 (yw)^{|U|}(1-yw)^{|x|-|U|} P_x(\one_U,b)
 \prod_{i=1}^k
 \binom{\mu_i(x)}{b_i}w^{b_i}(1-w)^{\mu_i(x)-b_i}
\end{equation}
over $U\subseteq\supp x$ and $b\in\Z_{\ge0}^k$.
On each monomial, the Boolean part contributes at most its
$X$-degree to both degrees, and the integer part contributes at most
its $Y$-degree to the $w$-degree. The sum is thus a polynomial
of degrees at most $q$ in $y$ and $M$ in $w$, with value $p_x(x)$
at $(1,1)$. We can discard terms with $|U|>q$ or $|U|+\sum_i b_i>M$
before truncating modulo $(y^{q+1},w^{M+1})$. As before we evaluate
the resulting polynomial representative only after summation.

For fixed $U,b$, the factor $P_x(\one_U,b)$ is a product over
groups. Each binomial weight is computed in the group supporting its
measurement, and the Boolean weight separates as in \eqref{eq:group}.
Thus a product of group sums suffices even when $b$ is infeasible.
For $|U|=u$ there are $\binom{M-u+k}{k}$ choices of $b$.
This proves \eqref{eq:degree-cost}.

The extra variable multiplies the coefficient array size by $M+1$.
The generalized binomial coefficients needed for a single weight have
$O((M+1)(Q+\log(M+2)))$ bits since $|\mu_i(x)|\le2^{Q-1}$.
They can be computed by exact integer arithmetic and then reduced,
with no factorial inversion. Enumeration can be sequential, so the
explicit spectral construction retains polynomial space and
a polynomial overhead in the bit model.
\end{proof}

More generally, for maximum group size $w_0$ and $b_0$ separately
measured bits, replace $9L+N/r$ by $b_0+w_0$.
If only $M'$ occurrences use deformations of degree at most $R-1$
or ordinary measurement variables, use $M'$ in the joint degree
and $q=\lfloor M'(R-1)/Q\rfloor$. All other occurrences must then be
unchanged local inputs or separately fixed bits.

\paragraph{Relation to interpolation.}
The integer identity is a form of Newton interpolation on a lower
set, as in the Boolean case~\cite{dyn-floater}. For example, without
the Boolean variables, truncating the weight of $b$ at total order
$M$ in $w$ and evaluating at one gives
\[
 \prod_i\binom{\mu_i}{b_i}
 \binom{M-\sum_i\mu_i}{M-\sum_i b_i}.
\]
This follows by the alternating partial sum of the binomial series.
The last factor couples the groups. Retaining $w$ until the group
products have been evaluated avoids that coupling.

\section{Exact arithmetic in one prime-power ring}\label{sec:ring}
For the construction in Appendix~\ref{app:design}, every prime
factor of a base denominator is at most $Q$. Fix any prime $p>Q$
and use
\begin{equation}\label{eq:ring}
 \mathcal R_N=\Z/p^e\Z,\qquad e=\min\{i\ge1:p^i>2^N\}.
\end{equation}
Every base denominator and every nonzero difference of nodes is
invertible. Measurement constraints in \eqref{eq:group} are tested
as integer equalities before reducing coefficients.

\begin{lemma}[Hermite recovery without factorial division]\label{lem:hermite}
Let $\mathcal R$ be a commutative ring and let $t_1,\ldots,t_Q$ have
invertible pairwise differences. For every $J\ge1$, the coefficients of
$H(t_i+z)\bmod z^J$ determine every polynomial $H\in\mathcal R[T]$ of
degree less than $QJ$. Recovery uses polynomially many ring operations
and inversions of units.
\end{lemma}
\begin{proof}
Write the nodes as $t$ and set
\[
 G_t(T)=\prod_{a\ne t}(T-a)^J,\qquad
 b_t(z)=H(t+z)\pmod{z^J}.
\]
The constant coefficient $G_t(t)=\prod_{a\ne t}(t-a)^J$ is a unit.
The coefficients of $G_t(t+z)^{-1}\bmod z^J$ are consequently obtained
successively from its constant inverse. The required polynomial is
\begin{equation}\label{eq:CRT}
 H(T)=\sum_tG_t(T)
 \left.\left(\frac{b_t(z)}{G_t(t+z)}\pmod{z^J}\right)\right|_{z=T-t}.
\end{equation}
Each term has degree at most $QJ-1$. At node $t$ its jet is $b_t$, and
at every other node it vanishes to order $J$. The ideals $(T-t)^J$ are
pairwise comaximal because the node differences are units. A difference
of two candidate polynomials is therefore divisible by the monic
polynomial $\prod_t(T-t)^J$, of degree $QJ$, so must be zero. The
displayed construction has polynomial-size arrays and proves the cost.
\end{proof}

The coefficients of $z^j$ in $H(t+z)$ are also called Hasse
coefficients. A length-$J$ jet uses $0\le j<J$. At $J=p$ all
required factorials are still units. For $J>p$, ordinary derivatives
can lose information because $p!$ is a nonunit. For example,
$p^{e-1}z^p$ has all ordinary derivatives zero at zero modulo $p^e$
but is visible in a length-$(p+1)$ jet. The lemma requires no
factorial division.

Reducing the rational construction into $\mathcal R_N$ and applying
Lemma~\ref{lem:hermite} gives $H(0)=\#F$ modulo $p^e$. Since
\begin{equation}\label{eq:countbound}
 0\le\#F\le2^N<p^e,
\end{equation}
the canonical residue is the exact integer count. A single fixed
field could lose a positive count divisible by its characteristic.
Alternatively the modulus $Q!\,2^N+1$ exceeds the count and is coprime
to every integer from $1$ to $Q$. It dispenses with finding a prime.

\paragraph{Bit and storage costs.}
For fixed parameters, $p$ is fixed and each residue uses $O_p(N+1)$ bits.
Integer measurement values and their coefficients also have polynomial
bit length. Ring operations and unit inversions have polynomial bit cost.
The construction, bivariate arrays and interpolation records occupy
polynomial space, while the exponential loops can be traversed
sequentially. Choosing $p$ and the fixed spectral tables is finite
preprocessing absorbed into the parameter-dependent constant. Thus
\eqref{eq:cost} becomes a bit-operation bound with another polynomial
factor for this explicit construction.

\section{Parameters and the decision theorem}\label{sec:decision}
For each integer $s\ge64$ choose
\begin{equation}\label{eq:parameters}
 r=s^2,\quad Q=\lfloor s^4/2\rfloor,\quad
 R=\left\lceil\sqrt{2Q\ln(26s^6)}\right\rceil,\quad
 \tau=s^{-6},\quad D=r^{2Q}.
\end{equation}
Then $R\ge32$ and $Q\ge6R$. Indeed $\ln(26s^6)\le s$ at $64$ and
thereafter by differentiation, while $Q\ge s^4/3$. Thus
$R/Q\le\sqrt{6/s^3}+3/s^4<1/6$. The array dimension is at most
$s^{2s^4}$, with equality for even $s$.

\begin{proposition}[Sparse counting]\label{prop:sparse}
Fix $B$ and choose $s$ sufficiently large that $3BR/Q\le1/2$.
For the formulas in \eqref{eq:incidences} the exact count is computable
deterministically in polynomial space and time bounded by
\begin{equation}\label{eq:rate}
 \poly_{s,B}(N+m+1)2^{a_s(B)N},\quad
 a_s(B)=\Htwo(3BR/Q)+1/r+2B\tau Q
 =O_B\big((\log s)^{3/2}/s^2\big),
\end{equation}
where $\Htwo(x)=-x\log_2 x-(1-x)\log_2(1-x)$ with $0\log_2 0=0$.
\end{proposition}
\begin{proof}
Appendix~\ref{app:design} supplies the data for $N\ge D$.
For $N<D$, exhaustive search costs at most a fixed factor $2^D$
times a polynomial. In \eqref{eq:cost} the term $2^{9L}$ is fixed.
Since $q\le3BNR/Q$, the elementary entropy bound gives
$\sum_{u=0}^q\binom Nu\le(N+1)2^{N\Htwo(3BR/Q)}$.
The other two contributions are the group scan and the measurement
tuples. Finally $R/Q=O(\sqrt{\log s}/s^2)$ and
$\Htwo(x)=O(x\log(1/x))$ near zero. The space and bit costs follow
from Section~\ref{sec:ring}.
\end{proof}

\paragraph{Comparison at the same array dimension.}
Kintali's choice $r=s$, $Q=s^4$, $R=s^3$, $\tau=s^{-6}$ gives
the rate in \cite[Eq.~(4.2)]{kintali}. With just the subset saving
\eqref{eq:saving}, the term $5/s$ there becomes $2/s$, removing the
factor at most $2^{3N/s}$ for the inner loop. Table~\ref{tab:costs}
separates this saving from the larger effect of changing the spectral
parameters and tightening the group and measurement bounds.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Contribution at $s=64$ & Kintali & One subset & \eqref{eq:rate} \\
\midrule
Subsets & 0.31984586 & 0.27297086 & 0.06569104\\
Group assignments & 0.03125000 & 0.03125000 & 0.00024414\\
Measurements & 0.00585938 & 0.00585938 & 0.00024414\\
\midrule
Total & 0.35695523 & 0.31008023 & 0.06617932\\
\bottomrule
\end{tabular}
\caption{Exponent bounds per variable for at most three occurrences.
Entries are rounded separately. In all columns $D=2^{201326592}$.
The last column uses $Q=8{,}388{,}608$ and $R=21{,}756$.}
\label{tab:costs}
\end{table}

\subsection{Reducing the measurement and occurrence costs}

A group can compute the contribution of its own variables directly.
Only the remaining part of a linear form needs to be supplied by
measurements. When a variable belongs to its clause's group at every
node, we can leave that occurrence unchanged throughout the
interpolation. A spanning forest helps us arrange this for many
occurrences at once.

\begin{theorem}[Sparse counting with local occurrences]\label{thm:improved}
Let $s\ge64$, $r\ge2$, $1\le R\le Q/6$ be integers,
$D=r^{2Q}$ and $N\ge Ds^{16}$. For \eqref{eq:incidences} put
$C=2B$, $b_0=3B$. When every variable occurs at most three times,
use $B=C=1$ and $b_0=0$ instead. Write
\[
 C_s=C+2(1+3B)/s^2,\quad \omega_s=4\sqrt B/s^5,\quad
 \nu_s=(C_s+s^{-16})\beta .
\]
Here $\beta=\max_t k_t(K)/D$, where $k_t(K)$ counts the linear
measurements needed at node $t$ for one full array with the matrix
$K$ constructed in Theorem~\ref{thm:faces}.
One can use the upper bound \eqref{eq:face-beta}, or for $R\ge2$
the smaller of \eqref{eq:face-beta} and \eqref{eq:ratio-bound}.
If $C_s R/Q\le1/2$, the exact count can be computed in deterministic
polynomial space and $\poly(N+m+1)2^{\alpha N}$ bit operations with
\begin{equation}\label{eq:forest-rate}
 \alpha=\Htwo\left(\frac{C_s(R-1)}Q\right)+\frac1r+2\omega_s+\frac{b_0}{s^2}
    +(C_s+\nu_s)\Htwo\left(\frac{\nu_s}{C_s+\nu_s}\right).
\end{equation}
Within this fixed residual family and fixed $B$, there are choices with $D\le s^{2s^4}$ for which,
as $s\to\infty$ with $u=\ln s$,
\begin{equation}\label{eq:two-term-rate}
 \alpha=\frac{4\sqrt2\,C}{\ln 2}\frac{u^{3/2}}{s^2}
     \left(1-\frac{3\ln u}{8u}+O_B(1/u)\right).
\end{equation}
\end{theorem}

\begin{corollary}[Interpolation on Walsh intervals]\label{cor:bands}
The time and space bounds of Theorem~\ref{thm:improved} hold also
with $\beta=1/R$ or any upper bound on $\beta_{\rm bd}$ in
Proposition~\ref{prop:bands}. For fixed $B$ we can attain
$\alpha=O_B((\ln s)/s^2)$ within $D\le s^{2s^4}$. A uniform
polynomial-space algorithm counts satisfying assignments in
$\poly(N+m+1)2^{O_B(N(\log\log N)^{3/2}/\sqrt{\log N})}$ bit operations.
\end{corollary}
\begin{proof}
Use the same forest placement on each array and substitute
$P(T)\zeta$ from Proposition~\ref{prop:bands} for the original
deformation. Each slotted occurrence still has degree at most
$R-1$ in $T$ and is linear in the symbols. At a node its base
value uses local bits and integer measurements. Each positive-order
correction is linear in the Boolean inputs, so the proof of
\eqref{eq:forest-rate} applies unchanged. All divisions use units
modulo $Q!\,2^N+1$. The intervals, residue masses and Walsh
matrices can be formed exactly in polynomial time and space since
$2^Q\le D\le N$ and the binomial sums have $O(Q)$ bits.

Take $r=s^2$, $Q=\lfloor s^4/2\rfloor$, $R=\lceil\sqrt Q\rceil$.
Then $R/Q$ and $1/R$ are $O(s^{-2})$, and each entropy term
is $O_B((\ln s)/s^2)$. Use the largest power of two $s\ge64$
with $s^{2s^4+16}\le N$, falling back on exhaustive search if none
exists or $C_sR/Q>1/2$. These exceptions are bounded for fixed $B$.
As in Appendix~\ref{app:rate}, $s=\Theta((\log N/\log\log N)^{1/4})$,
which gives the stated exponent.
\end{proof}

\paragraph{Comparison with the fixed residual matrix.}
For at most three occurrences per variable, the leading coefficient
in \eqref{eq:two-term-rate} is smaller by a factor of $3\sqrt3$
than in Proposition~\ref{prop:parity-cost}. Replacing measurement
ranges by total degree accounts for $\sqrt3$. The spanning forest
reduces the bound on the number of deformed occurrences from $3N$
to $(1+o(1))N$, accounting for the remaining factor of three.

Appendix~\ref{app:forest} proves the theorem and examines how much
the placement can help. Theorem~\ref{thm:place-opt} and
Corollary~\ref{cor:jointcost} give matching terms for this estimate
when each array incurs its full measurement rank before the actual
variables are substituted. Repeated symbols and unused slots may
reduce the rank after substitution. The two-term comparison in
\eqref{eq:two-term-rate} is confined to that matrix family.
Proposition~\ref{prop:fullarray} treats the larger polynomial class.
Proposition~\ref{prop:actual} allows the ranks to fall after
substitution and still gives a matching order for the interval
estimate with a common set of separate bits.

\paragraph{Allowing the bits to change.}
For arbitrary polynomial rows, Proposition~\ref{prop:rotating}
shows how far the principal-minor inequalities alone go. They
leave a logarithmic gap. For the interval construction we can
do better. The same-face matrices are positive semidefinite,
so even their occupied principal submatrices retain many
independent columns. Theorem~\ref{thm:attain} proves a matching
order for the dimension charge on attainable Boolean images,
even when the separately revealed bits change. This concerns
common queries for arbitrary polynomials of the indicated degrees.
Counting a particular clause product may require fewer queries.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Placement at $s=64$ & $r$ & $Q$ & $R$ & Exponent\\
\midrule
Greedy & 4096 & 8,388,608 & 12,902 & 0.04457424\\
Spanning forest & 4096 & 8,388,604 & 11,754 & 0.01640932\\
Spanning forest & 1024 & 10,066,324 & 12,942 & 0.01597238\\
Spanning forest & 1131 & 9,924,030 & 12,846 & 0.01596826\\
\midrule
Forest, intervals & 1131 & 9,924,030 & 3,877 & 0.00909377\\
Forest, intervals & 2013 & 9,171,940 & 3,729 & 0.00899903\\
\bottomrule
\end{tabular}
\caption{Exponent estimates for exact counting with at most three
occurrences per variable, rounded to eight decimals. All rows use
the degree and face rank bounds. All rows fit $D\le 2^{201326592}$ and apply for
$N\ge2^{201326592}$. These choices need not minimize the bound at this value of $s$.}\label{tab:better}
\end{table}

For the first row of Table~\ref{tab:better}, keep the placement in
Appendix~\ref{app:design} with at most $13N/D$ copies and no heavy
bits. Use \eqref{eq:degree-cost} with $M\le3N$, $q\le3N(R-1)/Q$
and $k\le13b_R^*N$. This gives \eqref{eq:forest-rate} with
$C_s=3$, $\omega_s=b_0=0$ and $\nu_s=13b_R^*$. Rows two through four use
Theorem~\ref{thm:improved} with $\beta$ bounded by $b_R^*$.
The last two rows use
Corollary~\ref{cor:bands} with \eqref{eq:bandbound}, uniformly over
all orbit sizes. Comparing rows four and five holds $r,Q$ fixed
and changes the interpolation rule and $R$. The forest requires $Ds^{16}\le N$. At $s=64$, reserving $96$ bits
in $\log_2 D$ suffices. The second row reserves this space by using four fewer nodes.
These numbers compare analytic bounds on a sparse counting step,
before any sparsification loss. For instance, consider formulas in
this class with every variable used. Then $m\le3N$ after simplification.
At $N=2^{201326592}$ we have $\log_2(N+m)\le201326594$.
The last row gives an exponential factor below $2^{0.009N}$ up to
polynomial overhead. At the same size the tensor-contraction estimate
analyzed by Dias and Lima~\cite[Proposition~4.1]{dias-lima} still
charges at least $2^N$, since their necessary threshold for an
improvement is $\log_2(N+m)>1.03\times10^9$ (approximately).
This comparison concerns two upper-bound calculations. It gives
neither a lower bound on execution time nor a practical crossover.

\subsection{From sparse formulas to general 3-SAT}
We use ordinary decision sparsification~\cite[Corollary 1]{ipz}.
For every fixed $\eta>0$, a deterministic algorithm writes a 3-CNF
on $n$ declared variables as an OR of at most $2^{\eta n}$ formulas,
each with at most $C_\eta n$ clauses, in
$2^{\eta n}\poly_\eta(n+m+1)$ bit operations. The leaves retain
the declared variables. Their satisfying-assignment sets need not
be disjoint.

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
It suffices to treat positive rational $\varepsilon$, since a smaller
rational target gives the assertion for any positive real target.
Set $\eta=\varepsilon/2$, fix $B=\max(1,\lceil C_\eta\rceil)$,
and choose $s\ge64$ so large that $3BR/Q\le1/2$ and
$a_s(B)\le\varepsilon/2$. These choices precede the input.
Handle $n=0$ directly. Otherwise sparsify. Each leaf has at most
$3Bn$ incidences and is covered by Proposition~\ref{prop:sparse}
with $N=n$, without copying variables. Accept if any count is positive.
The time including preprocessing is at most
\[
 \poly_\varepsilon(n+m+1)2^{(\eta+a_s(B))n}
 \le\poly_\varepsilon(n+m+1)2^{\varepsilon n}.
\]
\end{proof}
Only the final OR uses decision. Summing ordinary leaf counts can
double-count solutions. With the disjoint modification of
Lemma~A.1 in Dell et al.~\cite[Appendix A]{dell}, choose $1/k\le\eta$ in that
lemma and use the corresponding incidence bound. The satisfying sets
then partition the original one and the same calculation gives a
fixed-rate counting algorithm by summing the counts. In this case choose $B$ from the
disjoint version's own occurrence bound and then choose $s$ as above.

\section{What the simplifications leave unchanged}\label{sec:limits}
The recovery still uses signed arithmetic and cancellation. To see why
one cannot simply replace it by satisfiability tests at the deformed
nodes, consider $x\wedge\neg x$ and replace both occurrences by
$\ell_0(T)x$, where $\ell_0(T)=1-T/(Q+1)$. Its deformed count is
\[
 H(T)=\ell_0(T)(1-\ell_0(T)).
\]
Although $H(0)=0$, every $H(t)$, $1\le t\le Q$, is positive. This example
illustrates the arithmetic obstruction for a simple deformation
outside the spectral construction.

General interpolation also has a degree obstruction. If $QJ\le d$, the zero polynomial and
$\prod_{t=1}^Q(T-t)^J$ have the same $J$ Taylor coefficients at all nodes,
but different values at zero over $\Q$. Both have degree at most $d$.
A shortcut would therefore need to use additional structure of the
particular counting polynomials.

Kintali's input threshold is $N_0(s)=\max\{12D^2,2Qr^2\}$
\cite[p.~16]{kintali}. At $s=64$ the baseline placement used in the
last column of Table~\ref{tab:costs} needs only $N\ge D$ at the
same array dimension. The forest uses its own threshold $Ds^{16}$.
Even so,
$\log_{10}D\simeq6.06\times10^7$. Neither bound is a prediction of a
practical crossover. Appendix~\ref{app:checks} records the finite
checks and their limits.

\paragraph{Open questions.}
The dimension bound in Section~\ref{sec:attain} already accounts for
relations among measurements on Boolean inputs. Can one exploit
identities specific to clause products to recover $H(0)$ with fewer
queries than are needed for arbitrary polynomials of the same degrees?

A separate question concerns the choice of deformation. Does the
dimension lower bound of Theorem~\ref{thm:attain} extend beyond
the padded interval construction to arbitrary polynomial rows
when the separately revealed variables may change from node to node?

\paragraph{Verification scope.}
The \href{https://stuarthadfield.me/research-notes/}{author's website}
hosts the latest public version. The
\href{https://github.com/stuartah/research-notes/tree/main/eth}{GitHub repository}
includes the revision history and
\href{https://github.com/stuartah/research-notes/tree/main/eth/source}{finite checks}
described in Appendix~\ref{app:checks}. These tests cover individual examples
and do not establish the general bounds. Corrections and further simplifications are welcome.

\paragraph{Attribution and licensing.}
This note adapts the spectral argument in OpenAI's
\emph{The Exponential Time Hypothesis is False}~\cite{openai},
following Kintali~\cite{kintali}. Material adapted from OpenAI remains
subject to the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License, Version 2.0}.
Original contributions to this note, including the exposition and
corresponding \LaTeX{} source, are licensed under the
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International License}.
Other third-party material retains its respective licensing terms.
The Apache license and attribution notice accompany both the PDF and source distribution.

\paragraph{Source editions.}
Ding's eight papers are cited in their original verification editions
at revision \texttt{b0e5a51b} of the repository below.\par\noindent{\small
\url{https://github.com/dch-and-Elara/some-research-inspired-by-openais-eth-preprint}.}\par\noindent
Each reference links to its specific PDF.

\bibliographystyle{unsrt}
\bibliography{bib}

\appendix
\section{Spectral deformation and sparse placement}\label{app:design}
We give the construction supplying the interface in
Section~\ref{sec:group}. The spectral idea and its fixed-parameter
organization are due to OpenAI and Kintali \cite{openai,kintali}.
For comparison see also the interval in O'Donnell~\cite{odonnell}
and the two-group splitting in Kominers~\cite[Section~4.2]{kominers}.
We allow high degrees in the placement and keep the group and
measurement costs separate.
Assume throughout that $r\ge2$, $R\ge1$ and $Q\ge6R$.

\subsection{Commuting swaps and a low-rank error}
Index an auxiliary array by
\[
 \mathcal B=([r]\times[r])^Q,\qquad D=r^{2Q}.
\]
Write a coordinate as $u=((a_u(t),d_u(t)))_{t\in[Q]}$.
Let $\Pi_t$ swap the two entries of pair $t$, and define the commuting
rational matrices
\[
 V=\prod_{t=1}^Q\Pi_t,\qquad
 W=\frac12\sum_{t=1}^Q(I-\Pi_t).
\]
For one pair an orthogonal eigenbasis consists of
\[
 e_{aa},\qquad e_{ab}+e_{ba}\ (a<b),\qquad
 e_{ab}-e_{ba}\ (a<b).
\]
Their swap eigenvalues are $+1,+1,-1$, respectively. The product
basis $\Psi$ has entries in $\{0,1,-1\}$. If $j(\psi)$ factors have
negative eigenvalue, then
$W\psi=j(\psi)\psi$ and $V\psi=(-1)^{j(\psi)}\psi$.
For a uniformly selected basis vector, $j$ is binomial with $Q$ trials
and success probability $(r-1)/(2r)$, hence mean between $Q/4$ and $Q/2$.

Take $b$ to be a nearest integer to $\E j-(R-1)/2$, breaking ties
downwards. The $R$ consecutive integers $b,\ldots,b+R-1$ lie in
$[0,Q]$ by the bounds on the mean and $Q\ge6R$. The two adjacent
excluded integers are both at distance $(R+1)/2$ from the interval
center, which is within $1/2$ of $\E j$. Thus every excluded integer
has distance at least $R/2$ from the mean. Interpolate
$f(j)=(-1)^j$ on this interval with $\deg f\le R-1$, and put
$K=Vf(W)$. An elementary binomial tail bound gives at most
\begin{equation}\label{eq:bad}
 c\le2D\exp(-R^2/(2Q))
\end{equation}
exceptional basis vectors. For clarity, if $Y$ is a Bernoulli variable,
$g(\lambda)=\ln\E e^{\lambda(Y-\E Y)}$ satisfies
$g(0)=g'(0)=0$ and $g''(\lambda)\le1/4$. Thus
$g(\lambda)\le\lambda^2/8$. Independence and the exponential Markov
inequality give
$\Pr(|j-\E j|\ge a)\le2e^{-2a^2/Q}$, which yields \eqref{eq:bad}.

The matrix $I-K$ vanishes on all other basis vectors, and for every
array $\zeta\in\Q^{\mathcal B}$,
\begin{equation}\label{eq:error}
 (I-K)\zeta=
 \sum_{\psi\in\Psi_{\rm bad}}
 \frac{1-(-1)^{j(\psi)}f(j(\psi))}{\langle\psi,\psi\rangle}
 \psi\langle\psi,\zeta\rangle.
\end{equation}
Thus the error is supplied by $c$ integer linear measurements
$\langle\psi,\zeta\rangle$, one for each basis vector outside the interval.
We may include an exceptional vector even if its coefficient is zero.

\subsection{Sparse disagreements give a low-degree deformation}
Expanding $Vf(W)$ gives a linear combination of permutation matrices,
each a product of all swaps except at most $R-1$ of them. Indeed an
expanded term in a power $W^k$, $k\le R-1$, contains swaps from at most
$k$ coordinates. Multiplication by $V$ cancels at most those coordinates.
Consequently
\[
 K[u,w]\ne0\quad\Longrightarrow\quad
 |E_{u,w}|\le R-1,\qquad
 E_{u,w}=\{t:a_w(t)\ne d_u(t)\}.
\]
Define the linear form in the auxiliary array by
\begin{equation}\label{eq:auxdeform}
 P_u(T;\zeta)=((I-K)\zeta)_u+
 \sum_{w:K[u,w]\ne0}K[u,w]
 \prod_{t\in E_{u,w}}(1-T/t)\,\zeta_w.
\end{equation}
It has degree at most $R-1$ and $P_u(0;\zeta)=\zeta_u$.
At node $t$, a non-error summand can survive only when
$a_w(t)=d_u(t)$. This is the local dependence used to assign each
factor to a group.

\subsection{Deterministic placement of sparse incidences}
Write $L=r^Q$, so $D=L^2$. Assume $N\ge D$ and $L\ge9$.
A schedule is a word in $[r]^Q$. We choose a schedule $a_v$ for
each variable and $d_e$ for each factor. At node $t$ the groups
are indexed by the letters $a_v(t)$ and the assigned group of a
factor is $d_e(t)$. The goal is to balance the groups and bound the
number of incidences sharing a pair of schedules. For a related
greedy labeling with distinct pairs, see O'Donnell~\cite[Lemma 4.1]{odonnell}.

\paragraph{High degrees.}
Call a variable heavy if it occurs more than $BN/(3L)$ times.
There are fewer than $9L$ such variables by \eqref{eq:incidences}.
Measure each heavy bit once at every node, within its own group, and
use $L_{e,v}(T;X)=X_v$ for its incidences. Its value is then available
to every group after conditioning on the measurements. If every
variable has at most three occurrences, there are no heavy bits
because $BN/(3L)\ge L/3\ge3$.

\paragraph{Variables.}
Give each light variable weight equal to its degree, and the heavy
ones weight zero. Order variables by nonincreasing weight. Identify
the alphabet with $\Z/r\Z$ and order all $L$ words in orbits of the
simultaneous cyclic shift of every letter. Each orbit contains $r$
words and uses every letter once at each node. Assign the variables
in order, cycling through this word list. Each group has size at most
$\lceil N/r\rceil$ by partitioning into complete orbits and a final
partial orbit, regardless of weights. Each word receives weight at most
\[
 BN/(3L)+M/L\le (10/3)BN/L.
\]
Indeed the first weight is at most $BN/(3L)$, and each later weight
on that word is at most the average of the preceding $L$ weights.
For a fixed word these preceding blocks are disjoint.

\paragraph{Factors.}
Keep loads $c_{a,d}$ counting light incidences with pair of schedules
$(a,d)$. Process one factor $e$ at a time. Let $A_e$ be the set of
distinct schedules of its light variables. Choose $d_e$ minimizing
$\sum_{a\in A_e}c_{a,d_e}$ before the update, breaking ties by the word
order. Since $|A_e|\le3$, the average over choices of $d_e$ is at most
$10BN/L^2$. Each updated entry increases by at most three, even if
all variables of a factor have the same schedule. Consequently
\begin{equation}\label{eq:balance}
 h:=\max_{a,d}c_{a,d}\le 10BN/D+3\le13BN/D.
\end{equation}
All choices are deterministic, with variable indices resolving weight
ties and factors taken in input order. When all degrees are at
most three, the variable sorting step can be omitted. Each word then
has weight at most $3\lceil N/L\rceil\le (10/3)BN/L$ since
$N/L\ge L\ge9$.

\subsection{Transfer to the original variables}
Take $h$ copies of the array, assigning light incidences with the same
label $u(e,v)=(a_v,d_e)$ to distinct copies. In the assigned slot store
the symbol $X_v$ and fill unused slots with zero. Use the corresponding
$P_{u(e,v)}$ as $L_{e,v}$ for that incidence. Repeated occurrences always
refer to the same original variable. If $h=0$ no arrays are needed.

At node $t$, the surviving local summands of \eqref{eq:auxdeform}
use only symbols in group $d_e(t)$, since $a_w(t)=d_e(t)$.
As in Kominers~\cite[Section~4.2]{kominers}, split each exceptional
measurement of \eqref{eq:error} in each copy by the first letter at $t$. The basis vector there is
either $e_{aa}$ or $e_{ab}\pm e_{ba}$, so at most two groups occur.
Fixing a group leaves at most one nonzero local entry and at most
two choices in each of the remaining $Q-1$ positions. Thus each
restricted measurement has coefficient $\ell_1$ norm at most
$2^{Q-1}$, even after repeated symbols are combined.

By \eqref{eq:parameters}, $2\exp(-R^2/(2Q))\le\tau/13$.
Equations~\eqref{eq:bad} and~\eqref{eq:balance} therefore give at most
\[
 2hc\le 2(13BN/D)(D\tau/13)=2B\tau N
\]
restricted measurements in addition to the heavy bits. This proves
all the conditions of Section~\ref{sec:group}. Finally, $W$ and the
squared basis norms require only powers of two in denominators.
Interpolation of $f$ uses differences of magnitude at most $R-1$,
and the factors in \eqref{eq:auxdeform} divide only by integers
from $1$ through $Q$. These are precisely the sources of denominators
needed in Section~\ref{sec:ring}.

\section{What the exponent estimate can achieve}\label{app:rate}

\subsection{The cost of scalar parity approximation}
The rate in \eqref{eq:rate} charges for all subsets up to the indicated
order, a full group scan and a uniform bound on the measurement ranges.
We ask how small this particular estimate can be when the spectral
polynomial and the parameters may vary. For a rational polynomial
$f$ of degree less than $R$, put
\[
 \beta(f)=\Pr[f(j)\ne(-1)^j],\qquad
 j\sim\operatorname{Bin}\big(Q,(r-1)/(2r)\big).
\]
In \eqref{eq:error} we can keep exactly these mismatches. At $B=1$,
using $h\le13N/D$ and two restrictions per vector gives the exponent
bound
\[
 A(r,Q,R,f)=\Htwo(3R/Q)+1/r+26Q\beta(f)
\]
apart from the fixed heavy-bit factor. Here the spectral data are
fixed and one may choose the modulus to avoid any extra denominator
primes of $f$. The result concerns this expression only. An algorithm
might exploit more structure in the measurements or the group sums.

\begin{proposition}[Leading constant at a fixed array budget]\label{prop:parity-cost}
Minimize $A$ over integers $r\ge2$, $R\ge1$, $Q\ge6R$ with
$r^{2Q}\le s^{2s^4}$, and rational polynomials $f$ of degree below $R$.
Then
\[
 \min A=\left(\frac{12\sqrt6}{\ln 2}+o(1)\right)
              \frac{(\ln s)^{3/2}}{s^2}\qquad(s\to\infty).
\]
\end{proposition}
\begin{proof}
Write $u=\ln s$ and $\rho_s=u^{3/2}/s^2$. For the schedule
\eqref{eq:parameters}, $3R/Q=(6\sqrt6+o(1))\sqrt u/s^2$ and
$1/r+26Q\beta(f)=O(s^{-2})$ by the centered interval bound.
The expansion $\Htwo(x)=x\ln(1/x)/\ln 2+O(x)$ proves the upper bound.

For the converse, consider any competing sequence with $A=O(\rho_s)$.
Then $\ln r\ge2u-O(\ln u)$ from the group term, so
$Q\le(1+o(1))s^4/2$ by the array budget. Also $R/Q=O(\rho_s)$ by
$\Htwo(x)\ge x$ on $[0,1/2]$. In particular $Q\to\infty$.
Put $p_0=(r-1)/(2r)\to1/2$.

Compare Ding's block estimate~\cite[Eq.~(F.A2)]{ding5} for a
retained interval. Here we count sign changes to allow any polynomial.
Take a block of $R+\lceil\sqrt Q\rceil$ consecutive integers centered
as closely as possible at $Qp_0$. It lies in $[0,Q]$ for large $s$.
At least $\lceil\sqrt Q\rceil/2$ of these integers are mismatches.
Indeed, each adjacent pair of matches forces a distinct real root
between them. A mismatch spoils at most two adjacent pairs and a
nonzero polynomial has at most $R-1$ roots. The zero polynomial
misses everywhere.

For any $k$ in this block put $v=k/Q$. At parameter $v$ the binomial
mass at $k$ is maximal, by ratios of successive probabilities.
It is at least $1/(4\sqrt Q)$, since variance at most $Q/4$
puts at least $3/4$ of the mass within $\sqrt Q$ of the mean.
Changing the parameter back to $p_0$ multiplies this mass by
$\exp(-Qd(v,p_0))$, where
\[
 d(v,p_0)=v\ln\frac v{p_0}+(1-v)\ln\frac{1-v}{1-p_0}
         =(2+o(1))(v-p_0)^2.
\]
The estimate is uniform by Taylor's theorem, since the second
derivative in $v$ is $1/(v(1-v))$ and the block has width $o(Q)$.
The farthest point lies within $(R+\lceil\sqrt Q\rceil)/2$ of the mean.
Summing the mismatches gives
\[
 \beta(f)\ \ge\ \tfrac18\exp\left[
 -\left(\tfrac12+o(1)\right)
 \left(R/\sqrt Q+\lceil\sqrt Q\rceil/\sqrt Q\right)^2\right].
\]
As $Q\beta(f)=O(\rho_s)$, first $R/\sqrt Q=\Omega(\sqrt u)$.
Together with $R/Q=O(\rho_s)$ this implies $Q=\Omega(s^4/u^2)$.
Hence $\ln(1/\beta(f))\ge6u-O(\ln u)$. Applying the display again,
now with $R/\sqrt Q\to\infty$, yields $R^2/Q\ge(12-o(1))u$.
The upper bound on $Q$ then forces
$3R/Q\ge(6\sqrt6-o(1))\sqrt u/s^2$.
Monotonicity of entropy on $[0,1/2]$ gives the claimed lower bound.
\end{proof}

\subsection{A uniform bound for sparse formulas}
For fixed $B$, the same construction gives a single polynomial-space
algorithm counting the solutions of \eqref{eq:incidences} in
\[
 \poly(N+m+1)\,2^{O_B(N(\log\log N)^2/\sqrt{\log N})}
\]
bit operations as $N\to\infty$. This is a translation of the spectral
bound for sparse inputs and makes no assertion about optimal general
3-SAT algorithms.

Indeed, choose the largest power of two $s\ge64$ with $s^{2s^4}\le N$.
Use exhaustive search if none exists. Then
$s=\Theta((\log N/\log\log N)^{1/4})$ by comparison with the next
power of two. For exact parameter selection, replace $R$ in
\eqref{eq:parameters} by the least integer from $32$ to $\lfloor Q/6\rfloor$
for which the binomial mass outside the centered interval is at most
$\tau/13$. The tail bound supplies such an integer no larger than the
original $R$. All tests use integer binomial sums over denominator
$(2r)^Q$. Use exhaustive search also if $3BR/Q>1/2$, which occurs
only for bounded $N$ at fixed $B$.

Here $D\le N$ and $Q,r,R\le N$. Enumerating the words, basis vectors,
and matrix entries, forming $f(W)$ by polynomial evaluation, and
constructing the deformations and all node data take polynomial work.
They can be computed directly modulo $Q!\,2^N+1$, with
$O(N+Q\log Q)$ bits per residue. Placement scans at most $L$ words
per factor. The arrays of \eqref{eq:group} have polynomial size,
and one can enumerate subsets and measurement tuples successively
with polynomial work per item, scanning one group at a time. These
bounds have absolute polynomial degrees. The factor $2^{9L}$ costs
at most $2^{9\sqrt N}$. Substitution in \eqref{eq:rate} gives the
stated bound.

\section{How many measurements must cross groups?}\label{app:orbits}

\subsection{The rank required at one node}

The bound $2hc$ can charge for a measurement even when the target
group could have computed its contribution locally. We first remove
this redundancy on one full auxiliary array, before substituting the
actual variables. Throughout, array entries are independent rational
inputs. Each measurement is a linear form supported on one source
group and is available to every target. Reconstruction is linear.

At node $t$, sources with $a_w(t)=g$ are free to the targets with
$d_u(t)=g$. The minimum number of additional measurements to supply
$(I-K)\zeta$ is therefore
\begin{equation}\label{eq:rankcost}
 k_t(K)=\sum_{g=1}^r\operatorname{rank}_{\Q}
 (I-K)[\{u:d_u(t)\ne g\},\{w:a_w(t)=g\}].
\end{equation}
Indeed, vary only sources in $g$. The measurements there must span
all the displayed rows. Conversely a row basis for each group suffices
by linearity. At this node the other part of \eqref{eq:auxdeform} is
already local. Repeated variables, unused slots or relations after
substitution can reduce the actual cost further.

Partition the array into orbits by fixing the unordered pair of
letters at every position. An orbit with $m$ unequal pairs is a
binary cube of dimension $m$, with bits specifying their orientations.
Allow $K$ to be any rational matrix supported within orbits, with
\[
 K[u,w]=0\quad\text{unless the orientation distance is at least }m-R+1 .
\]
This is exactly $|E_{u,w}|\le R-1$ within each orbit. It permits
nonsymmetric entries and different rules on different orbits.
In particular the deformation still has degree at most $R-1$.
We refer to these as the allowed orbit matrices. This restriction is
stronger than the general disagreement condition in
Appendix~\ref{app:design}.

\begin{theorem}[Simultaneous bounds at every node]\label{thm:faces}
For a fixed $t$ ignore orbits in which the pair at $t$ is equal.
For each remaining orbit set
\[
 B_m=\sum_{0\le j\le (m-R)/2}\binom{m-1}{j},\qquad
 L_t=\sum_{\text{remaining orbits}}2B_m.
\]
An empty sum is zero. Every allowed orbit matrix has $k_t(K)\ge L_t$.
One explicit matrix satisfies $k_t(K)\le2L_t$ for all $t$ at once.
Its measurements have integer coefficients of $\ell_1$ norm at most
$2^{Q-1}$, and every base denominator has prime factors at most $Q$.
\end{theorem}
\begin{proof}
In \eqref{eq:rankcost} the blocks from distinct orbits have disjoint
row and column sets. Within one remaining orbit, fixing a source letter
at $t$ selects one orientation face. Precisely the targets in that
same face require information from this source group. The two faces
therefore contribute the two principal ranks of $I-K$.
On either face a ball of radius $\lfloor(m-R)/2\rfloor$ has diameter
at most $m-R$, so the corresponding principal submatrix of $I-K$ is
the identity. This proves the lower bound when $m\ge R$, and otherwise
the bound is zero.

For the upper bound use the Walsh basis on each orbit. A character
indexed by a set $S$ of unequal positions has eigenvalue
$(-1)^{|S|}f_m(|S|)$ for $K=Vf_m(W)$ on that orbit. The expansion in
Appendix~\ref{app:design} allows any $f_m$ of degree below $R$.
We may use different polynomials because the swaps preserve the
orbits. Set $K=I$ on orbits with $m<R$.
On a face fixed at $t$, a character of weight $j$ on the other $m-1$
bits gives the average of the two eigenvalues, one with $t$ in $S$
and one without. Indeed the zero extension of a face character is
half the sum or difference of the corresponding full characters.
The principal block of $I-K$ thus has eigenvalues
\[
 1-(-1)^j g_m(j),\qquad
 g_m(j)=\tfrac12(f_m(j)-f_m(j+1)).
\]
For $m\ge R$, interpolate parity by $f_m$ on $R$ consecutive levels
starting at $\lfloor(m-R+1)/2\rfloor$. Then $g_m$ agrees with parity
on the first $R-1$ of these levels. The two remaining tails among the
$m-1$ free bits each have size at most $B_m$ by symmetry. This also
works for $R=1$, when $g_m=0$. Measuring the corresponding face
characters suffices on both faces, for every choice of $t$.
Only powers of two and differences between interpolation nodes enter
the denominators. Each character reads at most $2^{m-1}$ entries.
\end{proof}

Write $\beta=\max_t k_t(K)/D$. For each node the conditional
distribution of the number $n$ of other unequal pairs, given an
unequal pair at $t$, is $\operatorname{Bin}(Q-1,1-1/r)$ under a
uniform array position. The preceding construction uses at most
a fraction
\begin{equation}\label{eq:face-beta}
 b_R=2\exp\big(-(R-1)^2/(2(Q-1))\big)
\end{equation}
of $D$ measurements per node. Indeed the normalized lower ball size
is $\Pr[\operatorname{Bin}(n,1/2)\le(n+1-R)/2]$, bounded by the
one-sided tail estimate of Appendix~\ref{app:design}. For $n=0$ use
the trivial count directly. All operations are polynomial in $D,Q$.
In particular this bound is also valid if we measure both indicated
tails without testing the eigenvalues for zero.

\paragraph{A sharper finite estimate.}
For $\ell=R-1\ge1$, let $n_*$ be the largest integer at most $Q$ of
the same parity as $\ell$. The bound $\beta\le b_R$ can be supplemented by
\begin{equation}\label{eq:ratio-bound}
 \beta\le b_R^*=
 \frac{n_*+\ell+2}{(\ell+1)\sqrt{1+3\lceil n_*/2\rceil}}
 \exp\left(-\frac{\ell^2-(\ell\bmod 2)}{2(n_*+1)}\right).
\end{equation}
Indeed the one-sided tail on $n\le Q-1$ bits is the probability
that a symmetric random walk is at least $\ell$ at time $n$. If the
parity is wrong, taking one extra step cannot lose this event.
For matching parity, taking two extra steps changes the probability
by one quarter the mass at $\ell-2$ minus one quarter the mass at $\ell$,
which is nonnegative. Hence the largest tail needed is bounded by
the one at $n_*$. Successive masses in that tail have ratio at most
$(n_*-\ell)/(n_*+\ell+2)$. The geometric sum and the two tails give the
factor $(n_*+\ell+2)/(\ell+1)$ times the mass at $\ell$.

At time $2j$ the central mass is at most $(1+3j)^{-1/2}$, by
induction using the ratio $(2j-1)/(2j)$ from the previous even time.
At time $2j-1$ the mass at one equals the central mass at $2j$.
Moving outwards from the center to site $i$ in steps of two multiplies
the mass by $(1-x)/(1+x)\le e^{-2x}$ at each step,
where $x=(i-1)/(n_*+1)$ for that step. Summing these exponents
gives \eqref{eq:ratio-bound}.

\paragraph{A bound without the orbit restriction.}
We apply Tulsyan's triangular restriction
\cite[Theorem~5.1 and Proposition~5.2]{tulsyan} separately to
each source block, reserving the mismatch at the selected node.
For an arbitrary matrix $K$ supported on $|E_{u,w}|\le R-1$, fix $t$ and let
$A(u),D'(u)$ count, outside $t$, the letters of $a_u,d_u$ respectively
in a fixed subset of $\lfloor r/2\rfloor$ letters. For each $g$ take
indices with $a_u(t)=g\ne d_u(t)$ and $D'(u)-A(u)\ge R-1$.
Between these indices a nonzero $K[u,w]$ forces $A(w)>A(u)$,
since one mismatch is spent at $t$. Thus the corresponding principal
block of $I-K$ is unit triangular. Summing over $g$ yields
\[
 k_t(K)/D\ge(1-1/r)\Pr[X-Y\ge R-1]
\]
for independent $X,Y\sim\operatorname{Bin}(Q-1,\lfloor r/2\rfloor/r)$.
This argument does not give the same leading constant as the orbit
bound. Neither argument bounds arbitrary node-dependent deformations.

\subsection{Two terms of the optimized orbit bound}\label{sec:orbit-second}

For an orbit-preserving matrix $K$ with the stated support constraint,
let $\beta$ be the maximum over nodes of the sum of the nonlocal
source ranks divided by $D$. Fix $C\ge1$ and $\lambda>0$, and set
\[
 E(b)=(C+\lambda b)\Htwo\left(\frac{\lambda b}{C+\lambda b}\right),
 \qquad
 A=\Htwo(CR/Q)+1/r+E(\beta).
\]
Here $E(0)=0$. The optimization concerns this cost expression, with
the incidence and measurement multipliers held fixed.

\begin{proposition}[Minimum estimate for fixed orbit residuals]\label{prop:orbit-second}
Minimize $A$ over the allowed orbit matrices and integers $r\ge2$,
$R\ge1$, $Q\ge6R$ with $CR/Q\le1/2$ and $r^{2Q}\le s^{2s^4}$.
With $u=\ln s$, as $s\to\infty$,
\[
 \min A=\frac{4\sqrt2\,C}{\ln 2}\frac{u^{3/2}}{s^2}
 \left(1-\frac{3\ln u}{8u}+O_{C,\lambda}(1/u)\right).
\]
\end{proposition}
\begin{proof}
Write $a=\sqrt u/s^2$ and $z=R/\sqrt Q$.
We first estimate the best possible $\beta$ for fixed $r,Q,R$ in
the range
\[
 r,Q=\Omega(1/(ua)),\qquad Q=O(s^4),\qquad R/Q=O(ua).
\]
In this range $z=O(u^{3/2})$. For a uniform array position the
pair at the selected node is off-diagonal with probability $1-1/r$.
Conditioned on this, the number $n$ of other off-diagonal pairs
has law $\operatorname{Bin}(Q-1,1-1/r)$. The two face bounds, divided
by orbit size and averaged, put the minimum $\beta$ between
$(1-1/r)\E T_n$ and twice this quantity, where
\[
 T_n=\Pr[\operatorname{Bin}(n,1/2)\le(n+1-R)/2].
\]
The same construction realizes the upper bound at all nodes.

For $Q(1-u^{-4})\le n\le Q$ we have, uniformly,
\[
 T_n\asymp e^{-z^2/2}/(1+z).
\]
Indeed let $j_0=\lfloor(n+1-R)/2\rfloor$. For
$j=j_0-i$, $0\le i\le\sqrt n/(1+z)$, Stirling's bounds give
\[
 2^{-n}\binom nj\asymp n^{-1/2}
 \exp\left(-\frac{(n-2j)^2}{2n}
       +O\left(\frac{(n-2j)^4}{n^3}\right)\right)
 \asymp n^{-1/2}e^{-z^2/2}.
\]
Here $(n-2j)^2/n=z^2+O(1)$ and the fourth-order term is $o(1)$.
Summing gives the lower bound. For $z\ge1$ the ratio of successive
masses going left is at most $j_0/(n-j_0+1)$, with gap from one
of order $z/\sqrt n$, giving the upper bound. For $z<1$ use $T_n\le1$.
The indicated range of $n$ has probability $1-o(1)$ by Markov's
inequality applied to $Q-n$. Also $T_n\le2T_Q$ for every $n\le Q$,
since a symmetric walk reaching at least $R-1$ at step $n$ has
probability at least half of adding a nonnegative increment by step $Q$.
Thus the same two-sided estimate holds for the minimum $\beta$.

Put $\ell_*=2u-\tfrac12\ln u$ and $x_*=2C\sqrt{\ell_*}/s^2$.
Choose
\[
 r=\lceil e^{\ell_*}\rceil,\qquad
 Q=\lfloor s^4u/\ln r\rfloor,\qquad R=\lceil 2\sqrt{uQ}\rceil.
\]
These choices are admissible for large $s$ and lie in the range
above. They give $CR/Q=x_*+O(a/u)$, $1/r\le a$ and
$\beta=O(s^{-2}/\sqrt u)$ for the constructed matrix. Since
$E(b)\asymp b\ln(2/b)$ for $0<b\le1$, this yields
$A\le\Htwo(x_*)+O(a)$.

Conversely any candidate with $A=O(ua)$ lies in the indicated
range. Indeed the group and entropy terms give $r=\Omega(1/(ua))$
and $R/Q=O(ua)$, using $\Htwo(x)\ge x$ on $[0,1/2]$. Since $R\ge1$,
this bounds $Q$ from below, and the budget bounds it from above.
We have $\beta=O(ua)$, so the tail lower bound gives
$z^2\ge4u-O(\ln u)$. Write
\[
 t=\max(0,\ell_*-\ln r),\qquad v=\max(0,4u-z^2).
\]
Both are $O(\ln u)$. The budget implies
\[
 CR/Q\ \ge\ \frac{C\sqrt{(4u-v)(\ell_*-t)}}{s^2\sqrt u}
 \ \ge\ x_*-O((t+v)a/u).
\]
By monotonicity and the derivative bound $O(u)$ near $x_*$, the
entropy can save at most $O((t+v)a)$ relative to $\Htwo(x_*)$.
If $t>0$, the group charge is $ae^t$. If $v>0$, the tail estimate
gives $\beta\gtrsim s^{-2}e^{v/2}/\sqrt u$, so $E(\beta)\gtrsim ae^{v/2}$
because $\ln(2/\beta)=\Omega(u)$. The exponential charges absorb the
linear saving up to $O(a)$. Indeed for fixed positive $c,C_0$ the
functions $ce^t-C_0t$ and $ce^{v/2}-C_0v$ are bounded below on the
nonnegative half-line. At zero the corresponding saving vanishes,
so no positive charge is needed there. This proves $\min A=\Htwo(x_*)+O(a)$.
Finally
\[
 x_*=2\sqrt2\,C a\left(1-\frac{\ln u}{8u}
                      +O((\ln u)^2/u^2)\right).
\]
Since $\ln(1/x_*)=2u-\tfrac12\ln u+O_C(1)$, the logarithm in
$\Htwo(x_*)=x_*(\ln(1/x_*)+1+O(x_*))/\ln 2$ contributes a relative
$-\ln u/(4u)$. Together with $-\ln u/(8u)$ above this gives
$-3\ln u/(8u)$, with relative error $O_{C,\lambda}(1/u)$.
\end{proof}

\subsection{Measuring the boundaries between intervals}\label{sec:bands}

The earlier construction uses a single residual $I-K$ at all nodes,
although the rows measured to supply it can vary. We now let the
nonlocal contribution itself depend on the node.
Use Ding's edge polynomials~\cite[Lemma~2 and Eq.~(9)]{ding1}.
In his shared construction, deleting a Walsh layer separates the
retained intervals. Here we keep all layers and measure a face
character only where the two weights paired at the current node lie
in different intervals.

\begin{proposition}[Measurements at interval boundaries]\label{prop:bands}
For $1\le R\le Q/6$ there is a rational matrix polynomial $P(T)$
on the full array with $P(0)=I$, degree at most $R-1$ and the same
source and target words as in Appendix~\ref{app:design}. At every
node, local variables and at most $D\beta_{\rm bd}$ group-supported
integer measurements suffice to compute $P(t)\zeta$, where
\[
 \beta_{\rm bd}=\max_{0\le n<Q}\ \min_{0\le b<R}
  2^{-n}\!\sum_{\substack{0\le j\le n\\ j\equiv b\pmod R}}\binom nj
 \ \le\ 1/R .
\]
The measurement norms and denominator primes satisfy the bounds of
Theorem~\ref{thm:faces}.
\end{proposition}
\begin{proof}
On a swap orbit let $J\subseteq[Q]$ list the $m$ unequal positions.
For $m=0$ use the identity. Otherwise take a minimizing residue $b$
for $n=m-1$. Partition $0,\ldots,m$ into intervals by cutting
between $j$ and $j+1$ whenever $j\equiv b\pmod R$. Each interval
$I$ contains at most $R$ integers. Interpolate $f_I(j)=(-1)^j$
on $I$ in degree at most $|I|-1$, with one convention.
If there is a cut, extend the final interval on the right to
length $R$ for interpolation, using the same parity values beyond
$m$. This padding ensures positivity on the cut characters
(Section~\ref{sec:attain}). It changes neither the cut set nor
the degree cap. For $S\subseteq J$ let
$\chi_S$ denote its Walsh character on the orientation cube.
On this orbit put
\[
 p_S(T)=(-1)^{|S|}f_{I(|S|)}
    \left(\sum_{i\in S}(1-T/i)\right),\qquad
 P(T)=2^{-m}\sum_{S\subseteq J}p_S(T)\chi_S\chi_S^{\mathsf T},
\]
where $I(j)$ contains $j$. Since $p_S(0)=1$, Walsh orthogonality
gives the identity at zero. Only powers of two, node indices and
nonzero differences within an interval enter the denominators.

If $t\notin J$, the whole orbit is local. Otherwise each orientation
face at $t$ supplies inputs to the opposite face locally. On either
same-face block the character indexed by $S\subseteq J\setminus\{t\}$
has eigenvalue
\[
 \tfrac12\bigl(p_S(t)+p_{S\cup\{t\}}(t)\bigr).
\]
Indeed the two full characters coincide up to sign on that face.
The term $1-t/t$ vanishes, so the eigenvalue is zero whenever the
two weights share an interval. For each cut weight $j$ measure the
$\binom{m-1}j$ corresponding signed sums on each face. Each sum
uses one source group and has norm at most $2^{m-1}$ even after
repeated symbols and zeros are substituted. The number divided by
$2^m$ is exactly the residue mass displayed above. Summing over
orbits proves the bound, and averaging over residues gives $1/R$.
Breaking ties by the largest residue, the cuts depend on $m$ alone, so one polynomial works at every node.
\end{proof}

\paragraph{What the boundary rule saves.}
The order $O(1/R)$ already follows by adapting Ding's layer
deletion~\cite[Theorem~A and Eq.~(9)]{ding1}. On each $m$-cube
delete a least-mass residue of the weights modulo $R+1$.
This deletes at most $2^m/(R+1)$ characters and leaves runs of
at most $R$ weights. Use $p_S=1$ on deleted layers and the
interval polynomial elsewhere. Every pair of retained endpoints
cancels as before. Each deleted character touches only one pair
in the current direction, which can be supplied by two face
sums. The resulting charge is at most $2/(R+1)$ per entry.
Thus this alternative also gives the order in
Corollary~\ref{cor:bands} with the same enumeration.
The boundary rule improves the uniform allowance to $1/R$.
These are upper bounds, not a factor-two separation of ranks.

\paragraph{Which cuts minimize the charge?}
For $n=m-1$ adjoin virtual cuts $-1,n+1$ to any partition into
intervals of at most $R$ weights. Consecutive cuts have gaps at
most $R$. Let $a$ be the last cut at or below $n/2$. Replace the
real cuts by all integers in $[0,n]$ congruent to $a$ modulo $R$.
Starting at $a$ and moving left, each new cut is at or to the left
of the corresponding old one. Starting just above $a$ and moving
right, each is at or to the right of its counterpart. The virtual
endpoints ensure that every new real cut has a real counterpart.
Unimodality of $\binom nj$ shows that this cannot increase the sum.
Thus the minimum residue mass gives the exact minimum for the rule
that pays for every boundary character. For the padded block every cut
eigenvalue is positive by Section~\ref{sec:attain}. Substitution
can still reduce rank.

\paragraph{A finite bound.}
Pascal's identity makes each normalized residue mass at $n+1$
the average of two neighboring masses at $n$, so the minimum
is nondecreasing. It suffices to evaluate it at $n=Q-1$.
Put $z=R-((n+R)\bmod 2)$. For $R\ge2$,
\begin{equation}\label{eq:bandbound}
 \beta_{\rm bd}\le
 2\sqrt{\frac{2}{\pi n}}\,
 \frac{\exp(-(z^2-1)/(2Q))}{1-\exp(-4z^2/Q)} .
\end{equation}
Indeed choose $b\equiv\lfloor(n+R)/2\rfloor\pmod R$.
On either side the successive distances $|2j-n|$ are at least
$z+2iR$, $i\ge0$. The central mass is at most $\sqrt{2/(\pi n)}$.
For even $n$ integrate $\cos^n x\le e^{-nx^2/2}$ on $[0,\pi/2]$
and multiply by $2/\pi$ (integration by parts gives the central
mass). For odd $n$ the central mass equals that at $n+1$.
The successive binomial ratios as in \eqref{eq:ratio-bound} give
a further factor at most $\exp(-((2j-n)^2-1)/(2Q))$.
Since $R\ge z$, the majorants on each side decrease by a factor
at most $\exp(-4z^2/Q)$ per step. Sum the two geometric series.

\paragraph{Leading constant for the boundary estimate.}
For fixed $B$ and $C$ as in Theorem~\ref{thm:improved}, minimize
\eqref{eq:forest-rate} with $\beta=\beta_{\rm bd}$ under that
theorem's parameter conditions and $r^{2Q}\le s^{2s^4}$, taking
$N\ge s^{2s^4+16}$. The minimum is
\[
 \left(\frac{2\sqrt2\,C}{\ln 2}
  \min_{a>0}\{a+G(a)\}+o(1)\right)\frac{\ln s}{s^2},
 \qquad G(a)=2\sqrt{\frac2\pi}
 \sum_{j\ge0}\exp\bigl(-(2j+1)^2a^2/2\bigr).
\]
This constant concerns the displayed estimate with the worst orbit
size in the measurement allowance.

Indeed the normalized residue masses at $n$ decrease weakly with
cyclic distance from $n/2$. This holds at zero. Averaging neighbors
preserves the ordering around the new center, since a point at
distance $x$ averages the two previous values at offsets $x\pm1/2$.
Consecutive distances share one term, and at either endpoint the
other term reflects by symmetry. Thus at $n=Q-1$ the residue
$\lfloor(n+R)/2\rfloor\bmod R$ minimizes the mass. If
$R/\sqrt Q\to a\in(0,\infty)$, Stirling's formula on each side of
the center gives $\sqrt Q\,\beta_{\rm bd}\to G(a)$, since for the
$j$th point on either side, starting at zero,
$|2k-n|/\sqrt n\to(2j+1)a$. The pointwise majorants in the proof
of \eqref{eq:bandbound}, multiplied by $\sqrt Q$, are bounded by
$O_a(\exp(-c_a j^2))$ for some $c_a>0$. The minimum exists by
continuity and divergence of $a+G(a)$ at both ends.

Take $r=s^2$, $Q=\lfloor s^4/2\rfloor$ and
$R=\lceil a\sqrt Q\rceil$ for the upper bound. Conversely, writing
$u=\ln s$, a competing cost $O_B(u/s^2)$ implies
$\ln r\ge2u-O(\ln u)$ and $Q\le(1+o(1))s^4/2$.
The two entropy terms force $(R-1)/Q,\beta_{\rm bd}=O_B(s^{-2})$
by monotonicity near zero. In particular $Q\to\infty$ since
$R\le Q/6$ and all residue masses at $Q-1$ are positive.
If $R\le\sqrt Q$, each residue meets the central block
$|k-n/2|\le\sqrt Q$ in $\Omega(\sqrt Q/R)$ points, each of mass
$\Omega(1/\sqrt Q)$. Thus $R=\Omega_B(s^2)$ in this case.
If $R>\sqrt Q$, the degree bound $(R-1)/Q=O_B(s^{-2})$ first
gives $Q=\Omega_B(s^4)$. In either case $Q=\Theta_B(s^4)$ and
$R=\Theta_B(s^2)$. Along any subsequence with $R/\sqrt Q\to a$,
the two entropy terms sum to
$(2C/\ln 2)(a+G(a)+o(1))u/\sqrt Q$. The bound on $Q$ gives the
claimed lower constant, attained by the choices above.

\section{Using the incidence graph to reduce the degree}\label{app:forest}

Each occurrence sent through an array contributes at most $R-1$ to the
degree of $H$. If its variable and clause use the same word, we can
instead leave the occurrence equal to $X_v$ at every node. We group the vertices along a spanning forest. This requires a
larger input threshold for a given array size. All formulas have width at most three.

\begin{proposition}[Placement using a spanning forest]\label{prop:forest}
Let $s\ge64$, $r\ge2$ and $Q\ge1$ be integers with $D=r^{2Q}$, $N\ge Ds^{16}$ and
$M\le3BN$. Set
\[
 C=2B,\quad b_0=3B,\quad
 C_s=C+2(1+3B)/s^2,\qquad \omega_s=4\sqrt B/s^5.
\]
If each variable occurs at most three times take $B=C=1$ and $b_0=0$.
There is a deterministic polynomial-time placement with groups of
size at most $N/r+\omega_s N$, at most $(b_0/s^2+\omega_s)N$ separately measured
bits and at most $C_sN$ array incidences. It needs at most
$\lceil C_sN/D\rceil$ copies of the array.
\end{proposition}
\begin{proof}
Put $H_0=s^2$. Start with the bipartite incidence graph on variables
and clauses. Measure every variable of degree above $H_0$ as a separate
bit and remove its edges, keeping all vertices. This costs at most
$b_0N/H_0$ bits. Reuse the measured bit unchanged at its occurrences.
There are at most $(1+3B)N$ vertices, as every remaining original
clause had at least one incidence before the removals.

In each connected component take a rooted spanning tree. Working
upwards, whenever the remaining subtree at a vertex reaches $H_0$
vertices, detach it as a part. At most one smaller remainder is left
in each component. Thus each part has at most
$1+H_0(H_0-1)\le H_0^2$ vertices, and a component with $v\ge H_0$
vertices has at most $2v/H_0$ parts. A smaller component needs one
part and has no crossing edges. A component with $e$ edges and $b$
parts has at most $e-v+b$ crossing edges, since at least $v-b$
tree edges stay inside. The clause side has at least $e/3$ vertices.
In the bounded-occurrence case the variable side also has at least
$e/3$. Hence the number $M_*$ of crossing edges satisfies
\[
 M_*\le C N+2(1+3B)N/H_0=C_s N .
\]
Every other remaining occurrence can use its own symbol unchanged.

Give each part an independent uniform word in $[r]^Q$, shared by
all its variables and clauses. Let $n_{tg}$ be the group sizes and
$c_{ad}$ the crossing counts by ordered word pair. Consider
\[
 Z=\sum_{t,g}(n_{tg}-N/r)^2+
   D\sum_{a,d}(c_{ad}-M_*/D)^2.
\]
For each node, summing the group variances gives at most the sum of
squared variable counts in the parts, at most $H_0^2 N$.
A crossing edge joins distinct parts and has a uniform word pair.
Before multiplying by $D$, expand the cell sum as an ordered
pair sum. Edges
sharing no part give zero covariance. Every other pair contributes
at most one after summing over cells, since its contribution is the
probability of identical cells minus $1/D$.
The crossing degree of a part is at most $H_0^3$, giving
\[
 \E Z\le QH_0^2 N+2DH_0^3 M_*\le 7B D H_0^3N .
\]
Here $Q\le 4^Q\le D$ for every $Q\ge1$. Fix the words successively, always minimizing the
conditional expectation of $Z$. It suffices to expand the squares
and enumerate the words of at most four parts per term, with at
most $r^Q=\sqrt D\le\sqrt N$ choices per part. This is deterministic
polynomial work, including the rational comparisons. In the resulting
placement,
\[
 |n_{tg}-N/r|\le\sqrt Z\le\sqrt{7B}\,N/s^5\le\omega_s N.
\]
Set $h=\lceil C_s N/D\rceil$. Keep at most $h$ crossing occurrences per
cell, filling the available slots first. By Cauchy--Schwarz the number
discarded is at most
\[
 \sum_{a,d}(c_{ad}-h)_+
 \le\sqrt{D\sum_{a,d}(c_{ad}-M_*/D)^2}\le\omega_s N .
\]
Measure the variable of each discarded occurrence as a separate bit,
once per distinct variable. Use its value unchanged at that occurrence,
even if another occurrence uses an array slot. Give the retained
occurrences distinct slots with the specified words and fill unused
slots with zeros. Within a part the source and target words agree at
all nodes, so all internal occurrences are local. This proves every
claim, including the case of isolated vertices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:improved}]
Use Theorem~\ref{thm:faces} on each of the $h$ copies. The number of
measurements needed at any node, apart from individual bits, is at most
$hD\beta\le (C_s+s^{-16})\beta N$. There are at most $C_sN$ deformed
occurrences. Each gives degree at most $R-1$ in $T$ and at most one
in the joint recovery variables. Upon fixing the singleton bits, every
unchanged occurrence uses a local variable or a known bit. Hence it
contributes zero to both degrees. Apply the proof of Proposition~\ref{prop:integer-thinning}
with these degree bounds. In \eqref{eq:degree-cost} the exponent
$9L+N/r$ is replaced by $(b_0/s^2+2\omega_s+1/r)N$, the sum
of the bit and group bounds in Proposition~\ref{prop:forest}.
Bound the second binomial by its value at $u=0$.
For integers $i,j\ge0$ we have
$\binom{i+j}j\le2^{(i+j)\Htwo(j/(i+j))}$, with value one at $i=j=0$.
The exponent is increasing in each argument. Combining this with the
subset entropy estimate, group bound and separate bit count gives
\eqref{eq:forest-rate}. All interpolation and measurement denominators
obey the prime restriction of Section~\ref{sec:ring}. Constructing
the faces, assigning the words and evaluating the integer weights use
only polynomial overhead and space, since $D\le N$.

For the limiting assertion use the upper-bound choices of
Proposition~\ref{prop:orbit-second}. For these parameters $\beta=O(s^{-2}/\sqrt{\ln s})$.
Replacing $C$ by $C_s$ changes the subset entropy by
$O_B((\ln s)^{3/2}/s^4)$ by differentiation, and the measurement
multiplier stays bounded. The extra bit and group errors are
$O_B(s^{-2})$. These costs fit inside the stated remainder.
\end{proof}

\subsection{Limits of local placement}\label{sec:locality}

To bound the number of occurrences that any placement can keep
local, it suffices to consider one node. An occurrence is \emph{local}
at that node if its variable is in the group assigned to its clause.
A separately measured bit may also supply its occurrences. Treat all
other occurrences as requiring array slots. This is a restriction
on the representation. The proof uses the usual local sparsity
condition for small vertex sets (see, for example, \cite{kriv}).
We prove the needed bipartite version with its parameter dependence.

\begin{lemma}[Sparse formulas with few local occurrences]\label{lem:hardplace}
Fix integers $B\ge1$, $d\ge3B$, put $\alpha=3B/d$, and take
$0<\epsilon<1$. There is $\sigma>0$ such that for arbitrarily large
$N$ there are width-three formulas with $N$ declared variables,
at most $BN$ clauses, maximum occurrence count $d$ and the following
property. For every placement with groups of size at most $\sigma N$
and at most $bN$ separately measured bits, the required number of
array slots per declared variable is at least
\[
 3B-(1+\epsilon)(B+\alpha)-db-o_N(1).
\]
The formulas have distinct clauses with three different variables each.
\end{lemma}

\begin{proof}
Take $N$ with $\alpha N$ integral. In particular every $N$ is
allowed for $B=1,d=3$. Match the $d$ sockets of each of
$\alpha N$ variables uniformly to the three sockets of each of $BN$
clauses. The other variables are isolated. All literals can be positive.
The expected number of clauses with a repeated variable is $O_{B,d}(1)$
by a union bound on the three pairs in each clause. For a pair of
clauses, conditional on the first using distinct variables, the
probability the second uses the same three variables is $O_{B,d}(N^{-3})$.
With probability tending to one, deleting at most $\sqrt N$ clauses
therefore removes all repetitions.

Consider $k$ active variables and $j$ clauses, with $l=k+j$ and
$t=\lceil(1+\epsilon)l\rceil$. The probability that their induced
graph contains at least $t$ edges is at most
$\binom{3j}t(dk/(3BN))^t$, by exposing specified clause sockets
without replacement. The bound is zero if $t>3j$. Summing over
choices for a given $l$ gives at most
\[
 \binom{(\alpha+B)N}{l}2^{3l}
       \left(\frac{dl}{3BN}\right)^{(1+\epsilon)l}
 \le \left[C_1(l/N)^\epsilon\right]^l,\qquad
 C_1=8e(\alpha+B)(d/(3B))^{1+\epsilon},
\]
when $dl\le3BN$. Choose $\sigma$ with
$(d+1)\sigma\le\alpha$ and $C_1((d+1)\sigma)^\epsilon\le1/2$.
The sum for $1\le l\le(d+1)\sigma N$ tends to zero, by domination
by $2^{-l}$ and convergence for every fixed $l$.

In each group retain its active variables and only the clauses
assigned there that have a local occurrence. There are at most $dk$
such clauses. The preceding simultaneous bound thus applies to each
group, even after deletions. Summing charges at most
$(1+\epsilon)(\alpha+B)N$ local occurrences, since each active
variable and each clause is counted at most once. Separate bits
supply at most $dbN$ more. The number of remaining incidences before
these charges is $3BN-O(\sqrt N)$. This proves the lemma.
\end{proof}

\begin{definition}[Fixed orbit residuals and their cost]\label{def:placed}
For integers $s\ge64$ and $N\ge s^{2s^4+16}$, let
$\mathcal P_s(F)$ consist of the following choices for a simplified
width-three formula $F$ on $N$ declared variables.
Choose integers $r\ge2$, $Q\ge6R$, $R\ge1$,
$D=r^{2Q}\le s^{2s^4}$ and $h\ge0$. Use the same allowed rational
orbit matrix $K$ of Appendix~\ref{app:orbits} on all $h$ full arrays,
with $\beta=\max_t k_t(K)/D$ as in \eqref{eq:rankcost}.
At each node partition all $N$ declared variables into $r$ groups,
possibly empty, choose one group per clause
and allow separately measured bits. Each occurrence outside the
arrays must be local or supplied by a separate bit at every node.
A separate bit gives the value of one designated variable.
The set of slotted occurrences is fixed across nodes.
Each such occurrence uses a distinct slot with its variable's source
word and its clause's target word. Put
\[
 \xi=\frac{\text{number of slotted occurrences}}N,\qquad
 \upsilon=\frac{hD\beta}{N},
\]
and let $g,b$ be the maximum group size and maximum separate bit
count, respectively, divided by $N$. Charge the full ranks before
identifying symbols, the separate maxima and the product of the two
enumeration bounds. The resulting exponent estimate is
\begin{equation}\label{eq:placed-proxy}
 \mathcal C=\Htwo\left(\min\left\{\tfrac12,\frac{\xi(R-1)}Q\right\}\right)
 +g+b+(\xi+\upsilon)\Htwo\left(\frac{\upsilon}{\xi+\upsilon}\right),
\end{equation}
with the final term set to zero if $\xi+\upsilon=0$. For a class $\mathcal F$
of such formulas define
\[
 A_s(\mathcal F)=
 \sup_{N\ge s^{2s^4+16}}\ \sup_{F\in\mathcal F_N}
 \ \inf_{P\in\mathcal P_s(F)}\mathcal C(P),
\]
where $\mathcal F_N$ denotes its $N$-variable members.
\end{definition}

\begin{theorem}[Placement estimate for fixed orbit residuals]\label{thm:place-opt}
For the class $\mathcal F$ with at most three occurrences per variable,
$A_s(\mathcal F)$ has the two-term expansion \eqref{eq:two-term-rate}
with $C=1$. For the class with $M\le3BN$ at fixed integer $B\ge1$,
its leading coefficient, on the scale
$(\ln s)^{3/2}/s^2$, is $4\sqrt2(2B)/\ln 2$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:improved} supplies admissible representations since
$N\ge Ds^{16}$. They have $\xi\le C_s$, $\upsilon\le\nu_s$ and
$g+b\le1/r+2\omega_s+b_0/s^2$. Monotonicity of the two entropy
charges in this range gives the upper bounds. For the converse write $u=\ln s$,
$a=\sqrt u/s^2$. It suffices to consider costs $O_B(ua)$, so
$g,b=O_B(ua)$. For the occurrence bound take $d=3$, $B=1$ and
$\epsilon=K_0/u$ in Lemma~\ref{lem:hardplace}, with a sufficiently
large absolute constant $K_0$. For instance $\sigma=e^{-u}$ satisfies
both conditions there for all large $u$ if $K_0>\ln(16e)+1$.
Hence $g\le\sigma$. Choosing $N$ sufficiently large for each $s$
gives a single formula forcing $\xi\ge1-O(1/u)$ for all these
representations. For the density bound first fix $d,\epsilon$.
Then $g\le\sigma$ eventually, and by taking $d$ large and $\epsilon$
small we can force $\xi\ge 2B-\delta$ for any fixed $\delta>0$.

We give the comparison for both cases. Let $C=1$ or $2B$ respectively,
and write $\xi\ge C(1-\zeta)$ where $\zeta=O(1/u)$ in the first case
and $\zeta=\delta/C$ in the second. We take $\zeta<1/2$.
Distinct slots imply $hD\ge \xi N$, hence $\upsilon\ge \xi\beta$. Consequently
the final term in \eqref{eq:placed-proxy} is at least
$\xi(1+\beta)\Htwo(\beta/(1+\beta))$. In particular $\beta=O_B(ua)$.
Also $1/r\le g$. We cannot have $R=1$, since then the face lower
bound gives $\beta\ge(1-1/r)/2$. Thus $R/Q=O_B(ua)$ from the
first entropy term and $R-1\ge R/2$. This puts the parameters in
the range of the tail lower bound in Proposition~\ref{prop:orbit-second},
including $Q=\Omega_B(1/(ua))$. It follows that
$R^2/Q\ge4u-O_B(\ln u)$, in particular $1/R=o(1/u)$.

For large $s$ we have $CR/Q\le1/2$. By monotonicity and concavity
the first entropy term is at least
$(1-\zeta)(1-1/R)\Htwo(CR/Q)$. Together the three charges are
at least $(1-\zeta)(1-1/R)$ times $A$ of
Proposition~\ref{prop:orbit-second} with $\lambda=C$.
In the occurrence case multiplying by this factor loses at most
$O(ua)(\zeta+1/R)=O(a)$, within the remainder in
\eqref{eq:two-term-rate}.
For general density, take the lower limit as $s\to\infty$ and
then let $\delta$ tend to zero.
\end{proof}

\begin{corollary}[Joint estimate for fixed orbit residuals]\label{cor:jointcost}
The same conclusions hold if we count only variables with a slotted
occurrence and charge the actual joint sum in \eqref{eq:degree-cost}.
More precisely, let $vN$ count those variables and set
$q'=\lfloor \xi N(R-1)/Q\rfloor$. Replace \eqref{eq:placed-proxy} by
\[
 g+b+\frac1N\log_2
 \sum_{j=0}^{\min(vN,q')}\binom{vN}j\binom{\xi N-j+\upsilon N}{\upsilon N}.
\]
\end{corollary}
\begin{proof}
The upper bound follows from the same construction, bounding the
second binomial by its value at zero and counting subsets on all
variables. For the lower bound keep the families of
Lemma~\ref{lem:hardplace}, so $v\ge \xi/d$ is bounded below for each
fixed $d$. In the density argument we fix $d$ before sending $s$
to infinity. Reduce $\upsilon N$ to $\lceil \xi N\beta\rceil$ by monotonicity.
Write $z=\xi(R-1)/Q$ and $f(p,q)=(p+q)\Htwo(q/(p+q))$.
The terms at $j=0$ and $j=\lfloor N\min(v/2,z)\rfloor$ respectively
force
\[
 f(\xi,\xi\beta)=O_{B,d}(ua),\qquad
 v\Htwo(\min\{1/2,z/v\})=O_{B,d}(ua)
\]
for a competitive cost, with $u,a$ as in the theorem's proof.
Here and below the normalized rounding and binomial errors are
$O_{B,d}(\log(N+1)/N)$, negligible at our input threshold. This
follows from the entropy upper bound and the lower bound within a
factor $n+1$ for $\binom nj$, obtained by taking the modal probability
at bias $j/n$. Changing a count by one affects a logarithmic bound by
$O_{B,d}(\log(N+1))$.

Consequently $\beta=O_{B,d}(ua)$ and $z=O_{B,d}(a)$, the latter
by monotonicity since $\Htwo(C_2a/v)\sim 2C_2ua/(v\ln2)$ for fixed $C_2>0$
uniformly for $v$ bounded away from zero. At $j=\lfloor Nz\rfloor$
the two binomials together therefore contribute at least
\[
 v\Htwo(z/v)+f(\xi-z,\xi\beta)-O_{B,d}(\log(N+1)/N)
 \ \ge\ \Htwo(z)+f(\xi,\xi\beta)-O_{B,d}(a).
\]
Indeed replacing $v$ by one costs $O_{B,d}(z)$ by the entropy
expansion, and $f(\xi-z,\xi\beta)\ge(1-z/\xi)f(\xi,\xi\beta)$ by monotonicity
and homogeneity. Thus the joint charge is at least
$g+b+\Htwo(z)+f(\xi,\xi\beta)-O_{B,d}(a)$. This is the lower estimate
used in Theorem~\ref{thm:place-opt} after replacing $\upsilon$ by $\xi\beta$.
For $d=3$ the error fits the two-term remainder. For fixed $d$ it
vanishes after division by $ua$, before we send $d$ to infinity.
\end{proof}

The model still charges each slot for the full deformation degree
and every copy for its full measurement ranks. Reusing occurrences,
taking ranks after substitution, exploiting cancellation in the
polynomials, or changing the deformation can all fall outside the
theorem. The obstruction concerns the cost of this representation,
even for formulas with positive literals whose decision problem is
trivial.

\subsection{A lower bound for general polynomial arrays}
\label{sec:fullarray}

We finally remove the matrix support condition entirely. Keep the
placements and charges of Definition~\ref{def:placed}, but allow
any rational $D\times D$ polynomial $P(T)$ with $P(0)=I$ and
degree at most $R-1$. Keep the same words for the rows and columns of every full array.
At node $t$ replace $I-K$ in
\eqref{eq:rankcost} by $P(t)$ to define $k_t$, and put
$\beta=\max_t k_t/D$. We still charge these ranks on each full copy.
This includes the earlier deformations because adding a local
matrix does not change any foreign block.

\begin{proposition}[Order of the full-array estimate]\label{prop:fullarray}
For either formula class of Theorem~\ref{thm:place-opt} the resulting
worst-case infimum is $\Theta_B((\ln s)/s^2)$, both for
\eqref{eq:placed-proxy} and for the joint sum of
Corollary~\ref{cor:jointcost}.
\end{proposition}
\begin{proof}
The upper bound follows from the construction of
Corollary~\ref{cor:bands}. For the converse we specialize Ding's
principal determinant argument~\cite[Theorem~1]{ding2}.
Color $\lfloor r/2\rfloor$ letters red. For an array index $w$ let
$Z_w$ count red letters in its source word minus those in its target
word. Restrict to the principal set $U=\{w:Z_w>0\}$. At node $t$
let $\Delta_t$ be the corresponding excess of red source columns
over red target rows on $U$. The local part has rank at most
$|U|-\Delta_t$, and the foreign part has rank at most $k_t$ by
summing source blocks. Therefore
$\Delta_t\le k_t+\operatorname{nullity}P(t)_{U,U}$.
The principal determinant is one at zero and has degree at most
$(R-1)|U|$. Each node consumes at least its nullity in root
multiplicity, as constant row operations make that many rows vanish
there. Summing and dividing by $D$ gives
\[
 Q\beta+R-1\ \ge\ D^{-1}\sum_{w\in U}Z_w=\tfrac12\E|Z|,
\]
where $Z$ is the difference of two independent
$\operatorname{Bin}(Q,\lfloor r/2\rfloor/r)$ variables.
Its variance is at least $4Q/9$ and its fourth moment is $O(Q^2)$
by independence of the centered bounded increments. Hence
$\E|Z|\ge(\E Z^2)^{3/2}/(\E Z^4)^{1/2}=\Omega(\sqrt Q)$.

Use Lemma~\ref{lem:hardplace} with $B=1$, $d=3$ and fixed small
$\epsilon$. These formulas belong to both classes. For a competitive
cost $O_B((\ln s)/s^2)$, $g,b=o(1)$, so the slotted fraction
$\xi$ and the active fraction $v\ge\xi/3$ are bounded below on
sufficiently large examples. Also $1/r\le g$, whence the budget
gives $Q=O(s^4)$. The determinant bound forces at least one of
$\beta,(R-1)/Q$ to be $\Omega(1/s^2)$.
In the first case the measurement density $\upsilon\ge\xi\beta$
makes the term at $j=0$ cost $\Omega((\ln s)/s^2)$ in normalized
logarithm. In the second case take
$j=\lfloor N\min\{v/2,\xi(R-1)/Q\}\rfloor$ and use the first
binomial. In either case a binomial with top of order $N$ and lower index
at least a constant times $N/s^2$ and at most half the top suffices.
For the first case one can reduce the lower measurement count to
$\lfloor cN/s^2\rfloor$ for a small fixed $c>0$, reducing the top
by the same amount as the lower index. Both claims follow from the entropy estimates in
Corollary~\ref{cor:jointcost}, with rounding loss
$O(\log(N+1)/N)$ for the reduced counts.
The product estimate dominates the joint sum, so the same lower
bound applies to it.
\end{proof}

This conclusion depends on charging independent array entries before
substitution. It gives no lower bound on counting time when the
algorithm can exploit repeated variables or choose other statistics.

\subsection{Charging the rows of the formula itself}

There is a second comparison in which repeated variables are
identified first. We allow even a measurement mixing source groups
at unit cost. This relaxation is useful for a lower bound, although
the grouped algorithm needs more structure to evaluate such measurements.

\begin{definition}[Enumeration after substitution]\label{def:actual}
Keep $s,N,r,Q$, the budget $r^{2Q}\le s^{2s^4}$, the partitions,
clause groups and $g$ of Definition~\ref{def:placed}. Use a single set
$S$ of $bN$ separately revealed variables at all nodes.
For each occurrence of variable $i$ take any rational polynomial
row on the $N$ variables equal to $e_i^{\mathsf T}$ at zero,
before applying the literal sign. No array is required.
Let $\Delta$ be the sum of row degrees. Count in $M'$ every
nonconstant row and every constant row for a variable outside $S$
that is foreign to its clause at some node. Let $V'$ count columns
outside $S$ having a nonconstant entry.

At node $t$ delete columns in $S$ and let $k_t$ be the minimum
rank after subtracting any rational matrix supported on local
entries (equal source and target groups). Put $k=\max_t k_t$.
This is the maximum, over nodes, of the minimum number of shared
linear forms for linear recovery with local inputs, by rank
factorization. Charge
\[
 g+b+\frac1N\log_2
 \sum_{j=0}^{\min\{V',M',\lfloor\Delta/Q\rfloor\}}
 \binom{V'}j\binom{M'-j+k}{k}.
\]
\end{definition}

\begin{proposition}[Order after substitution]\label{prop:actual}
For either class of Theorem~\ref{thm:place-opt}, the supremum over
sizes and formulas of the infimum of this charge is
$\Theta_B((\ln s)/s^2)$. The order is unchanged if each shared
form must be supported on a single source group.
\end{proposition}
\begin{proof}
For the upper bound the forest chooses the same high-degree and
overflow variables throughout. With the parameters of
Corollary~\ref{cor:bands}, $M'\le C_sN$, $V'\le N$,
$\Delta\le C_sN(R-1)$ and $k\le\lceil C_sN/D\rceil D/R$,
even with group support. The same entropy bounds apply.

For the converse use Lemma~\ref{lem:hardplace} as above with
$\epsilon<1/4$. Assume $g+b=O_B((\ln s)/s^2)$, so $Q=O(s^4)$.
At each node at least $cN$ occurrences outside $S$ are foreign
for some absolute $c>0$, by the single-partition edge count in
that lemma. Thus $M'\ge cN$. For each occurring variable outside
$S$ select once and for all an occurrence maximizing its number
$h_i$ of foreign nodes, as in Ding~\cite[proof of Corollary~2]{ding2}.
Since there are at most three occurrences per variable,
$\sum_i h_i\ge cNQ/3$.

We may assume $k<cN/24$, since otherwise the $j=0$ term already
suffices. At a node color the
groups independently red or blue with equal probability. Among
selected foreign occurrences with inactive columns (not counted
by $V'$), a quarter in expectation have red source and blue target.
Their rows restricted to those columns give an identity matrix,
unchanged by subtracting any local matrix. Hence there are at most
$4k$ such foreign occurrences at the node. Summing gives
$QV'+4Qk\ge cNQ/3$, so $V'=\Omega(N)$.

Ding samples a principal set in the proof of his Corollary~2.
Here we sample the colors first and choose the set from the
resulting imbalances. Use independent colors for every node and group. Let $Z_i$
be the sum over nodes of the red source indicator minus the red
target indicator for the selected occurrence. Its distribution is
symmetric with variance $h_i/2$ and fourth moment $O(h_i^2)$.
The moment inequality above gives $\E(Z_i)_+=\Omega(\sqrt{h_i})$
for $h_i>0$. Since $\sqrt{h_i}\ge h_i/\sqrt Q$, some coloring gives
$\sum_i(Z_i)_+=\Omega(N\sqrt Q)$, without independence across variables.

Take the selected rows and corresponding columns for $Z_i>0$.
Their determinant is one at zero and has degree at most $\Delta$
by multilinearity. At each node a local matrix has rank at most
the number of blue source columns plus the number of red target
rows. The remainder has rank at most $k_t$, also on this restriction.
Summing the resulting nullity inequalities as in
Proposition~\ref{prop:fullarray} yields
\[
 \Delta+Qk\ge\sum_i(Z_i)_+=\Omega(N\sqrt Q).
\]
Thus $k$ or $\Delta/Q$ is at least $c'N/s^2$. Use the $j=0$
term in the former case and $j=\lfloor c'N/s^2\rfloor$ in the
latter, decreasing $c'$ if necessary. The binomial estimates in
the preceding proof finish the argument.
\end{proof}

The fixed set $S$ permits a single principal minor throughout.
Changing that set at each node could remove different columns.
The proof also charges the sum of row degrees even if the final
product has cancellations. It gives no time lower bound for
algorithms that avoid the displayed enumeration.

\subsection{Separate bits that vary by node}\label{sec:rotation}

How much does the preceding argument lose when a different set
$S_t$ of at most $bN$ bits can be revealed at each node?
Use Definition~\ref{def:actual} with $b=\max_t|S_t|/N$, removing
$S_t$ in the definition of $k_t$. In $M'$ count a constant row
if there is a node where it is foreign and its variable unrevealed.
For $V'$ we can even take the minimum over nodes of the number
of columns outside $S_t$ with a nonconstant entry.

Let $U$ be any subset of occurring variables and select one
occurrence $f(i)$ per $i\in U$. Write $d_{f(i)}$ for its row
degree, $a_i(t)$ for the source group and $c_{f(i)}(t)$ for the
clause group. Define the excess
\[
 E_t(U,f)=\max_{A\subseteq[r]}\sum_{i\in U}
 \left(\mathbf1_{i\notin S_t}\mathbf1_{a_i(t)\in A}
                      -\mathbf1_{c_{f(i)}(t)\in A}\right).
\]
On the selected minor the unrevealed columns in $A$ have local
entries only in rows assigned to $A$. The remaining columns,
including the revealed ones, have rank at most their number.
Subtracting the local part on the unrevealed columns leaves
rank at most $k$ there. The principal determinant argument therefore yields
\begin{equation}\label{eq:rotating}
 \sum_t(E_t(U,f)-k)_+\le\sum_{i\in U} d_{f(i)} .
\end{equation}
This excess accounts exactly for the support constraint alone.
One can pair unrevealed columns to distinct rows within each
group up to the smaller count, then pair revealed columns to
remaining rows.

For comparison, allow arbitrary nonnegative integers $d_f$
per occurrence, $\Delta=\sum_f d_f$ and $k$, imposing only
\eqref{eq:rotating} for every selection in place of polynomial
realizability. In this numerical comparison use $M'=M$ and $V'=N$.

\begin{proposition}[Rotating bits and the principal-minor bound]
\label{prop:rotating}
Put $u=\ln s$ and $v=\ln u$. For both classes, the worst-case
infimum of the rotating charge is
$\Omega_B(\sqrt{uv}/s^2)$. This order is sharp for the numerical comparison
that keeps only \eqref{eq:rotating} as the constraint linking
degrees, ranks and placements and charges all occurrences and
all $N$ columns in the two binomials.
\end{proposition}

\begin{proof}
Take the hard formulas of Lemma~\ref{lem:hardplace} as before.
Suppose along some sequence the charge is $o(\sqrt{uv}/s^2)$.
Again $Q=O(s^4)$, $b=o(1)$ and $M'=\Omega(N)$.
The $j=0$ term forces $k=o(N)$, so at each node the
inactive-column argument on a linear number of distinct
unrevealed foreign variables gives $V'=\Omega(N)$.
Using the two binomials separately gives
\[
 k/N,\ \Delta/(NQ)=o\left(s^{-2}\sqrt{v/u}\right).
\]
Indeed an index at least $\epsilon N s^{-2}\sqrt{v/u}$ in
either bound would cost $\Omega_\epsilon(\sqrt{uv}/s^2)$
by reducing it to this scale. The same implications hold in
the numerical comparison using all occurrences and columns.

On any $L$ nodes select one occurrence per occurring variable
maximizing its foreign count $h_i$ on those nodes.
Since $\sum_i h_i=\Omega(NL)$, at least $cN$ variables have
$h_i\ge cL$ for an absolute $c>0$. Among these, a constant
fraction have both $d_{f(i)}\le C\Delta/N$ and at most $CbL$
exposures, by averaging for large enough $C$.
Choose independent fair colors for every group at each of
the $L$ nodes. For each such variable the red source count
minus the red target count, ignoring exposures, is distributed
as $Z_i\sim\operatorname{Bin}(2h_i,1/2)-h_i$.
Choose $U$ where this difference exceeds $C(\Delta/N+bL)$
among those variables. Applying \eqref{eq:rotating} then taking
expectations gives
\[
 Lk\ge\sum_i \mathbb E\big(Z_i-C(\Delta/N+bL)\big)_+ ,
\]
with the sum over the retained variables. Bounded $Q$ is
impossible by using $L=1$, since $\Delta/N+b=o(1)$.

Write $d=1+\Delta/N$ and choose
$L=\min(Q,\lceil d/b\rceil)$, using $Q$ if $b=0$.
Then $L\to\infty$ and $d+bL=o(L)$. As in the binomial
lower estimate in Appendix~B, summing a block of
$\lfloor\sqrt L\rfloor$ consecutive values starting at
$\lceil C(d+bL)+\sqrt L\rceil$ gives
\[
 k/N\ \ge\ \frac{c_1}{\sqrt L}
      \exp\big(-C_1(d+bL)^2/L\big).
\]
Indeed each mass is at least $c_2L^{-1/2}$ times the exponential
by Stirling's bounds and a quadratic bound on binary relative
entropy near $1/2$. Each excess is at least $\sqrt L$.
Now $(d+bL)^2/L=O(d^2/Q+bd)=o(v)$ by the assumed charges.
Thus $k/N\ge s^{-2}u^{-o(1)}$, a contradiction.

For sharpness of this proof method, take
\[
 r=s^2,\quad Q=\lfloor s^4/2\rfloor,\quad
 d=\left\lceil\sqrt{Qv/u}\right\rceil,\quad
 p=64\sqrt{uv/Q}.
\]
Assign every row the formal degree $d$. Choose independent
uniform words for variables and clauses. Always reveal variables
of degree above $s^2$ in the incidence graph, at most $3BN/s^2$.
Reveal each other variable independently at each node with
probability $p/2$.

Fix masks $A_t$ with $L>0$ nonempty masks. For each occurrence
of a low-degree variable write $Z$ for its contribution to the
sum of the masked excesses over all nodes. With $\lambda=p/8$,
$\mathbb E e^{\lambda Z}\le1$, since the factor at each node is
at most
\[
 \exp\left(\frac{|A_t|}{r}\left[
 (1-p/2)(e^\lambda-1)+e^{-\lambda}-1\right]\right)\le1
\]
for large $s$. Hoeffding's inequality also bounds
$\Pr[Z\ge x]\le e^{-x^2/(2L)}$ for $x\ge0$, since the mean is
nonpositive. Taking the geometric mean of the tail bounds gives
\[
 \mathbb E(Z-d)_+
 \le e^{-pd/16}\int_d^\infty e^{-x^2/(4L)}\,dx
 \le (2L/d)e^{-pd/16}.
\]
High-degree variables contribute zero positive excess.
The sum over all occurrences exceeds
$12BN(L/d)e^{-pd/16}$ with probability at most
$\exp(-\Omega_B(N e^{-pd/8}/(s^4d^2)))$ by bounded differences.
Indeed changing a variable word and exposure vector changes the
sum by at most $s^2L$ and changing a clause word by at most $3L$.
Since $pd=64v+o(1)$ and $N\ge s^{2s^4+16}$, this beats the
$2^{rQ}$ choices of masks. Standard binomial concentration also
gives $g\le2/r$ and $b\le p+3B/s^2$ simultaneously with positive
probability.

Set $k=\lceil12BN e^{-pd/16}/d\rceil$. For any $U,f$ choose
maximizing masks where $E_t>k$ and empty masks elsewhere.
The positive-excess bound gives \eqref{eq:rotating} even for
these choices. The degree charge is $O_B(ud/Q)$, the measurement
charge $O_B(uk/N)$ and the remaining charge $O_B(p+s^{-2})$.
Their sum is $O_B(\sqrt{uv}/s^2)$.
\end{proof}

This last construction gives numerical data satisfying the
principal-minor inequalities. Whether polynomial rows realize
comparable costs remains open. The gap to the fixed-pool upper
bound is a factor of order $\sqrt{u/v}$.

\subsection{Interpolation on attainable measurements}\label{sec:attain}

The simplex in \eqref{eq:degree-cost} treats its integer coordinates
as indeterminates. How much smaller can the space become when one
uses all relations that hold on the measured Boolean cube?

Let $A$ be a rational matrix on $n$ input bits. Write
$\mathcal H(A,V,q,M)$ for the space over $\Q$ of functions on the
cube spanned by
\[
 x_U f(Ax),\qquad U\subseteq V\subseteq[n],\quad
 |U|\le\min(q,M),\quad \deg f\le M-|U|.
\]
Here $x_U=\prod_{i\in U}x_i$. For arbitrary families of
polynomials in two formal inputs with these joint degrees,
$\dim\mathcal H$ is exactly the deterministic worst-case number of common linear queries
needed for diagonal recovery over $\Q$ in the model of
Proposition~\ref{prop:queries}. Indeed, the functionals evaluating
at $(x_V,Ax)$ span a space of this dimension. Querying a basis
suffices. If the queries on the zero transcript fail to span an
evaluation, a polynomial in their common kernel changes the answer
when placed at that assignment alone. This allows no inference that
a specific family of clause products requires so many queries.

\begin{lemma}[Independent columns and attainable functions]\label{lem:attain}
Take $U_0\subseteq V$ and $J\subseteq[n]\setminus U_0$. For an integer
$0\le d\le\min(q,M-|J|)$,
\[
 \dim\mathcal H(A,V,q,M)\ \ge\
 \left(\sum_{j=0}^d\binom{|U_0|}j\right)
 \#\{\text{linearly independent column subsets of }A_J\}.
\]
\end{lemma}
\begin{proof}
First consider polynomials of degree at most $|J|$ on $A_Jx_J$.
Write $\ell_i(u)=a_i^{\mathsf T}u$ for column $a_i$. For degree
$j$, the coefficient of $x_S$ with $|S|=j$ in
$(u^{\mathsf T}A_Jx_J)^j$ on the cube is $j!\prod_{i\in S}\ell_i(u)$.
Thus the rank in top degree equals the dimension of the span of
these products, since a polynomial vanishing on all rational $u$
is zero and powers of linear forms span the homogeneous polynomials
by polarization. Independent leading terms can be combined across degrees.

The span of the products over all subsets has dimension equal to
the independent-set count by the external zonotopal space theorem
of Holtz and Ron~\cite[arXiv Theorem~4.10]{holtzron}.
For the needed inequality, drop zero columns and induct. Modulo a
nonzero $\ell_i$, the image is the product space on the remaining
columns projected modulo $a_i$. Its kernel contains $\ell_i$ times
the product space on the remaining columns. These two contributions
count independent sets containing $i$ and avoiding $i$, respectively.

Take a list of that many polynomials $f_l$ of degree at most
$|J|$, independent as functions on $A_J\{0,1\}^{|J|}$.
For each $U\subseteq U_0$ of size at most $d$ use the functions
$x_U f_l(Ax-A_{U_0}\one_U)$. Set all bits outside $J\cup U_0$
to zero and successively fix $x_{U_0}=\one_U$ in increasing size.
The resulting block triangular evaluation has independent diagonal
blocks, proving the claim.
\end{proof}

\begin{theorem}[Attainable dimension for the interval construction]\label{thm:attain}
Keep the slot and word conventions and budget of Definition~\ref{def:placed}
with the padded interval polynomials of Proposition~\ref{prop:bands}
(choose the largest minimizing residue at each orbit size)
and allow any number of copies. Each slotted occurrence supplies
one input copy of its variable before applying literal signs.
Unused inputs are zero. We require only the corresponding occupied
output rows. At each node allow a different set of at
most $bN$ separately exposed variables. On the other variables
allow any rational linear measurements $A_t$ giving linear recovery of
the actual occurrence rows with the local inputs. Unslotted
occurrences use their original bits and may also use these
measurements when foreign. Write $\Delta$ for the sum
of the actual row degrees, $q=\lfloor\Delta/Q\rfloor$, $M'$ for
the number of slotted occurrences plus the unslotted ones foreign
at some node, and $V_t$ for the unexposed columns having a
nonconstant polynomial entry before evaluation. For either formula class of
Theorem~\ref{thm:place-opt}, the worst-case infimum of
\[
 g+b+N^{-1}\max_t\log_2\dim\mathcal H(A_t,V_t,q,M')
\]
is $\Theta_B((\ln s)/s^2)$. The same holds with group support.
This is a rational dimension bound for the common-query model.
It gives no lower bound for recovery over the residue ring or
for algorithms using identities specific to clause products.
\end{theorem}
\begin{proof}
For the upper bound use the forest construction, $R=\lceil\sqrt Q\rceil$
and its group-supported measurements. Count the spanning
monomials of $\mathcal H$ by the simplex in \eqref{eq:degree-cost}.
Even with $M'\le3BN$, the entropy estimates of
Corollary~\ref{cor:bands} give the claimed order.

Take the hard formulas of Lemma~\ref{lem:hardplace} with $B=1$,
$d=3$. We can assume $g+b=O_B((\ln s)/s^2)$ and hence $Q=O(s^4)$.
There are $\Omega(N)$ foreign occurrences per node.
If at any node a positive constant fraction are unslotted or
have inactive columns, discarding exposed variables still leaves
a linear number. Select distinct variables, retaining one such row
per variable. An unslotted row or an inactive column is a coordinate
on this square restriction, so the red-source blue-target argument
of Proposition~\ref{prop:actual} gives rank $\Omega(N)$
(treat the two types separately). The lemma with $d=0$ on
linearly many independent columns gives the claim, since
$M'=\Omega(N)$. We may therefore assume $|V_t|=\Omega(N)$ and
$\Omega(NQ)$ foreign slotted pairs of occurrences and nodes.

For bounded $Q$, the same conclusion on rank or $\Delta=\Omega(N)$
follows by the principal-minor argument of Proposition~\ref{prop:actual},
counting the exposed variables as at most $bN$ extra measurements
at each node. We now take $Q$ sufficiently large.
Some node $t$ has $\Omega(N)$ foreign
slotted occurrences in orbits with $m\ge c_0Q$ for a fixed
$c_0>0$. Indeed smaller orbits account for at most $3Nc_0Q$
foreign pairs in total.
At a cut $j=|S|$, write $l$ for the size of the left interval
and $u=t\sum_{i\in S}1/i$. Newton expansion from $j$ to the left
and $j+1$ to the right gives twice the same-face eigenvalue as
\[
 F_j(u)=\sum_{a<l}(-2)^a\binom ua+
            \sum_{a<R}2^a\binom{u+a}a .
\]
The second sum uses the right padding. For $u\ge0$ we have
$|\binom ua|\le\binom{u+a}a$, so $F_j(u)\ge2$.
Thus the same-face block is positive semidefinite and has
the span of the cut characters as its image.

For $R>\sqrt Q$ we show directly that the actual degree of a row
in an orbit of size $2^m$ is at least $\min(m,R-2)$ for $m\ge2$.
This suffices because $\Omega(N)$ slotted occurrences have
$m\ge c_0Q$ by the pair count above. The coefficient of the row's
own variable is the common diagonal polynomial $P_{xx}(T)$ on
its orbit, since the source words in that orbit are distinct.
If $m<R$ there are no cuts, so this polynomial equals one at zero
and vanishes at the $m$ unequal nodes. Suppose $m\ge R$. There
is at least one positive cut weight, using the largest minimizing residue $m-1$ for $m=R$.
For each cut define $\sigma(S)=\sum_{i\in S}1/i$ and
\[
 G_j(T)=\sum_{a=0}^{j}(-1)^a
    \sum_{\substack{S\subseteq J\\ |S|=j-a}}
       F_j(T\sigma(S)+a).
\]
At $T=t\in J$ pair each $S$ containing $t$ with $S\setminus\{t\}$
at index $a+1$. The arguments agree since $t\sigma(\{t\})=1$,
and the signs are opposite. The remaining terms give precisely the
cut's contribution to $2^m P_{xx}(t)$. Both sides have degree
at most $R-1<m$, so $2^m P_{xx}(T)=\sum_j G_j(T)$ identically.

For positive $j$ the polynomial $F_j$ has positive leading
coefficient and degree $d_j\ge R-2$. Indeed only for $l=R$
and $R$ even do the leading powers cancel, and then the
coefficient in degree $R-2$ is positive by the two products in
the binomial coefficients. The leading coefficient of $G_j$ is
that of $F_j$ times
$\sum_{a=0}^j(-1)^a\sum_{|S|=j-a}\sigma(S)^{d_j}$.
Expanding by the support of a product of $d_j$ reciprocals, a
fixed support of size $p\le j$ occurs with positive weight
\[
 \sum_{a=0}^{j-p}(-1)^a\binom{m-p}{j-p-a}
       =\binom{m-p-1}{j-p}.
\]
In particular singleton supports occur. A cut at zero contributes
only a constant. There is therefore no cancellation in the highest
degree. This proves $\Delta=\Omega(N\sqrt Q)$. Lemma~\ref{lem:attain}
with $J$ empty and $d=\lfloor cN/s^2\rfloor$ for small $c>0$
gives the result.

Now suppose $R\le\sqrt Q$. For every orbit with $m\ge c_0Q$ the mass of
each residue modulo $R$ under $\operatorname{Bin}(m-1,1/2)$
is $\Omega(1/R)$. A central window of width a sufficiently large
constant times $\sqrt m$ contains $\Omega(\sqrt m/R)$ terms in
each residue, each of order $1/\sqrt m$ by Stirling's bounds.

Delete the exposed columns and any further $\epsilon N$ columns,
with $\epsilon$ a sufficiently small constant. Each removed
variable loses at most three occurrences. Color groups to retain
$\Omega(N)$ of the remaining large-orbit occurrences with red
source and blue target. Restrict to those rows and their distinct
input variables. The local part vanishes, and the opposite face
contributes nothing since its source is blue. Thus the matrix on
this restriction is $K B_*$, where $K$ is the direct sum of the
occupied principal restrictions of the same-face blocks and
$B_*$ copies variables to the retained slots. Here the retained
slots include every occurrence on these faces of a retained variable.
If a retained variable also occurs in other orbits, those inputs
cannot contribute to these rows.

Write $\Pi$ for the corresponding principal restrictions of the
orthogonal projectors onto cut characters. Then $K$ and $\Pi$
have identical kernels by positivity. Each restricted diagonal
of $\Pi$ is the residue mass. A variable appears at most once
per orbit because the source words within it are distinct. Thus
$\operatorname{tr}(B_*^{\mathsf T}\Pi B_*)=\Omega(N/R)$,
whereas $\|B_*^{\mathsf T}\Pi B_*\|\le\|B_*\|^2\le3$.
The rank of the surviving measurement columns is at least
\[
 \operatorname{rank}(KB_*)=\operatorname{rank}(B_*^{\mathsf T}\Pi B_*)
 \ge \operatorname{tr}(B_*^{\mathsf T}\Pi B_*)/3=\Omega(N/R).
\]
Here the equality follows by comparing kernels, and the lower
bound holds after every such deletion.

Set $k=\lfloor cN/s^2\rfloor$ with $c$ small. Greedily
select $k$ independent columns. At each step at least $\epsilon N$
columns lie outside the current span, since deleting fewer
cannot reduce the rank below $k$. There are at least
$(\epsilon N)^k/k!$ independent $k$-sets. A uniform subset $J$
of size $\min(M',n)$ of the $n$ unexposed columns retains each
with probability at least $c_1^k$ for a constant $c_1>0$.
Apply Lemma~\ref{lem:attain} with $d=0$ and a choice of $J$
meeting the average. The normalized logarithm is
$\Omega((\ln s)/s^2)$ as claimed.

For clarity, the lower estimate also applies when $s$ grows
with $N$ as in Corollary~\ref{cor:bands}. With $B=1,d=3$
the two sides of the matching in Lemma~\ref{lem:hardplace}
have $3N$ sockets each for every integer $N$. Fix a sufficiently
small constant $\epsilon$ there. The failure probability tends to
zero independently of $s$, and the resulting locality constraint
holds for all placements simultaneously. The estimates above use
absolute constants on this family for sufficiently large $s$ and
$N\ge s^{2s^4+16}$. At the stated choice of $s$, multiplying the
normalized charge by $N$ gives order
$N(\log\log N)^{3/2}/\sqrt{\log N}$ in this model.
\end{proof}

\paragraph{The construction without padding.}
The same dimension order holds for the earlier convention of
interpolating only on the actual intervals, with arbitrary
minimizing ties, if the total number of slots $hD$ is $O_B(N)$
as in the forest placement. The proof above for a bounded number
of nodes is unchanged. For growing $Q$ and $R>C\sqrt Q$, use
the determinant argument on the slotted occurrences alone.
Their total number of foreign pairs is $\Omega(NQ)$, and
even before revealing any bits the supplied measurements suffice
with at most $hD/R$ per node. Hence
$\Delta+QhD/R\ge cN\sqrt Q$. For sufficiently large fixed $C$
the degree term alone suffices.

For $R\le C\sqrt Q$ the central window estimate still holds with
constants depending on $C$. Compare with padding at exactly the
same cuts. Only the last cut can have a different eigenvalue,
since uncut pairs still cancel. On each selected large orbit
its index is at least $m-R$, so the changed rank on both faces
is at most $2\sum_{a<R}\binom{m-1}a=2^{o(m)}$.
Relative to $2^m$ this is exponentially small in $Q$.
Summing over the selected orbits costs $o(N/R)$ in rank,
even after restriction and identification of columns.
The greedy argument therefore applies unchanged.

\paragraph{Arbitrary rows.}
If one replaces the interval polynomials by the arbitrary rows
of Section~\ref{sec:rotation} and uses its $M'$, the dimension
charge still has a lower bound $\Omega(\sqrt{\ln s}/s^2)$.
To see this, write $k$ for the maximum rank of the actual
measurement matrices. On the same hard formulas, assume $g+b$
is at most the proposed order, giving $Q=O(s^4)$.
We have $M'=\Omega(N)$, and the $d=0$ case of
Lemma~\ref{lem:attain} on independent columns charges at least
$\min(k,M')/N$ in the normalized logarithm. If $k=o(N)$ the
inactive-column argument gives $|V_t|=\Omega(N)$ at every node.

Take $L=\min(Q,\lfloor s^4/\ln s\rfloor)$. The coloring proof
of Proposition~\ref{prop:actual} on just these $L$ nodes, treating
the revealed columns as extra measurements, gives
$\Delta+L(k+bN)\ge cN\sqrt L$. Either $k/N+b\ge c/(2\sqrt L)$,
or $\Delta/(NQ)\ge c\sqrt L/(2Q)=\Omega(1/(s^2\sqrt{\ln s}))$.
In the latter case take $J$ empty in Lemma~\ref{lem:attain}
and use the Boolean binomial estimate. This proves the claim.
The matching dimension bound above uses positivity on the
occupied faces, which an arbitrary polynomial need not preserve.

\clearpage
\section{Source comparison and finite checks}\label{app:checks}
We compare with the pinned OpenAI manuscript
\cite[Lemma 3.3, Eq.~(3.14) and Appendix B]{openai} and Kintali's
26 October exposition~\cite{kintali} (accessed 10 December 2026).
Kintali gives the nested cost in Proposition 2.1, the coefficient
expansion in Section 2.3 and rational arithmetic in Section 4.1.
We retain the swaps and decision sparsification, regroup the subsets
as in Subbarao~\cite[Section~11]{subbarao} and work over one residue ring. Cyclic assignment and a greedy rule
control loads, singleton measurements handle high degrees and a
centered interval reduces the degree of the parity approximation.

\paragraph{Reproducing the checks.}
The separate \href{https://github.com/stuartah/research-notes/tree/main/eth}{source package}
includes the scripts, recorded results and SHA-256 manifest.
Run \texttt{python3 source/verify.py} from the extracted manuscript
directory to check the file hashes and repeat the tests.
\begin{table}[H]
\centering\small
\begin{tabular}{@{}lr@{}}
\toprule
Check & Cases\\
\midrule
Multilinear basis recovery, $N\le6$ & 20,935\\
Nonmultilinear monomial recovery & 106,016\\
Independently selected assignment-dependent families & 84\\
Prime-power Hermite reconstruction, including $J>p$ & 1,211\\
Small CNFs counted by exhaustive search & 2,482\\
\bottomrule
\end{tabular}
\caption{Finite algebraic checks retained from the original recovery
note. The CNF tests check the count-to-residue interface.}
\label{tab:checks}
\end{table}
The grouped algorithm also matches direct rational summation on
36 small deformations (180 jets and 36 reconstructions). The tests
include signed measurements, nonintegral coefficients and jet
lengths above the residue characteristic.

The script \texttt{source/check\_refinements.py} checks 240 bounded-degree
placements, 97,973 group restrictions of basis vectors, 44 triangular
minors and 116,508 monomial evaluations with signed weights.
Only the numerical rate comparisons use floating point.

A separate test in that script uses $r=2$, $Q=4$, $R=3$ and $N=8$.
It verifies all 65,536 entries in the spectral decomposition. The
ten incidences have distinct assigned slots. Using the actual degree
bound $M(R-1)=20$ gives $J=6$ at each of four nodes. All four jets
modulo $5^4$ match exhaustive rational summation, and Hermite
reconstruction recovers the count $120$, which vanishes modulo five.
This example tests the algebra outside the concentration regime.

The script \texttt{source/check\_sparse.py} tests 240 sparse placements
with 904,374 incidences, including 173 cases with a heavy variable.
For $N=2$, $q=1$ over $\mathbb F_2$ it enumerates 4,096 multilinear
families for each of the 64 ordered pairs of linear queries.
The target is uniform on all 11,089 transcripts, including
all 3,136 transcripts for the 16 pairs of point evaluations.

\paragraph{Recovery and placement.}
The additional recovery tests cover 5,250 integer binomial identities
and 48 grouped examples with 4,092 joint evaluation pairs over six
residue rings. Exact matrix tests check 294 face ranks and 172 source
blocks across 28 arrays, including degenerate cases. A separate forest
test compares conditional expectations with 51,931 enumerated completions,
checks 84 placements and compares 17,040 assignments at $T=0$. These
small examples use scaled part sizes and include discarded occurrences.
The rate script tests the finite tail estimates on 234,960 triples
and evaluates the first four rows of Table~\ref{tab:better} using 55-digit decimal arithmetic.
Two small regular configurations give 38,985 checks of the local
incidence bound including separate bits. The joint count is compared
to its upper and lower bounds in 29,220 cases.

\paragraph{Intervals and load bounds.}
The script \texttt{source/check\_intervals.py} checks 5,630 face
entries and 171,699 residue cases. A shortest-path computation
over all feasible gaps checks the minimum cut cost for
$1\le n\le99$, $1\le R\le n+1$. For two copies of a four-coordinate
binary orbit, it compares the direct jets with joint interpolation
after combining proportional rows on occupied slots. Hermite
reconstruction modulo $5^3$ gives nine satisfying assignments to
$(x_0\lor x_1)\land(\neg x_2\lor x_3)$ for both $R=2$ and $R=3$.
These small tests exercise the identities outside the asymptotic
parameter schedule. The last two rows of Table~\ref{tab:better}
use 60-digit decimal arithmetic.

The script \texttt{source/check\_actual.py} checks 5,120 group
colorings for 80 small polynomial systems with repeated variables.
It tests the inactive-column bound, determinant degree budget and
node imbalances. For two groups the minimum completion rank equals
the larger off-diagonal block rank. Indeed, factor each block
through that common dimension and use the two row and two column
factors to fill the diagonal blocks.

For the rotating model, \texttt{check\_rotation.py} tests 5,184
principal restrictions and 32,768 mask choices, including rank
budgets lowered artificially to exercise the maximization.
The script \texttt{check\_attain.py} checks 40 dimensions of joint
function spaces, 33 diagonal degrees, 1,622 positive eigenvalues
and 166 occupied face restrictions with nonconsecutive nodes.

These finite tests check local identities and arithmetic. They do not
reach the asymptotic threshold or certify the general arguments.

\end{document}